\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,amscd,mathtools,booktabs,longtable,array,calc}
\usepackage{float}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Chunqing Liu and Chuyu Liu},pdfsubject={CC BY 4.0},pdftitle={Numerical Primitive Inertia on Fourfolds: Invariance under Projective Birational Morphisms, Generically Finite Monotonicity, and Positivity for Uniruled Varieties},pdfkeywords={Numerical equivalence, primitive inertia, Hodge standard conjecture, birational morphism, generically finite morphism, uniruled fourfold}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}
\makeatletter
\def\ps@licensed{\let\@oddhead\@empty\let\@evenhead\@empty
\def\@oddfoot{\normalfont\rlap{\footnotesize\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother

\providecommand{\mathscr}[1]{\mathsf{#1}}
\allowdisplaybreaks[2]
\title{Numerical Primitive Inertia on Fourfolds:\\ Invariance under Projective Birational Morphisms, Generically Finite Monotonicity, and Positivity for Uniruled Varieties}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle\thispagestyle{licensed}
\begin{abstract}
For a smooth projective integral fourfold $X$, let $Q_X$ be the middle intersection form modulo numerical equivalence and let $\rho(X)=\dim N^1(X)$. The polarization-independent difference $\nu(X)=n_-(Q_X)-\rho(X)+1$ is the negative inertia of the numerical primitive form. We prove that $\nu$ is nondecreasing from target to source under any surjective generically finite morphism, including inseparable maps, and is invariant under projective birational morphisms in positive characteristic. The proofs use corrected trace-zero divisor products and a relative sign calculation on actual cycles carried by a weighted normal-crossings divisor. We then construct an actual smooth projective common source birational to $\mathbf P^1\times B$ and generically finite over any uniruled projective variety in positive characteristic, retaining the degree-one generic projective-line coordinate. Applied in dimension four this gives positive definiteness of the full numerical primitive middle form for every smooth projective uniruled fourfold in positive characteristic. Finally we show persistence of its negative inertia under taking the product of an arbitrary fourfold with a projective line, for the codimension-two primitive form on the fivefold. The statements concern numerical equivalence; no general fourfold positivity or comparison with homological equivalence is asserted.
\end{abstract}

\section{Introduction and statements}\label{sec:introduction}

For a smooth projective integral variety $X$ over an algebraically closed field, write $N^i(X)$ for its finite-dimensional rational space of codimension-$i$ cycles modulo numerical equivalence. The numerical pairing of complementary degrees is perfect, by the definition of numerical equivalence. All zero-dimensional products in this article mean their degrees. On a fourfold set
\begin{equation}
\label{eq:intro-display-01}
 Q_X(z,w)=\deg_X(zw),\qquad
 \rho(X)=\dim_{\mathbf Q} N^1(X),\qquad
 \nu(X)=n_-(Q_X)-\rho(X)+1,
\end{equation}
where $n_-$ denotes real negative inertia. We identify the geometric meaning of this difference before explaining its functoriality.

For an ample rational divisor $h$ define the full primitive space
\begin{equation}
\label{eq:intro-display-02}
 P_h^2(X)=\ker(h:N^2(X)\longrightarrow N^3(X)).
\end{equation}
By the ordinary divisor index theorem, $hN^1(X)$ is nondegenerate for $Q_X$, of inertia $(1,\rho(X)-1)$, with orthogonal complement precisely $P_h^2(X)$. Thus $P_h^2(X)$ is nondegenerate, and its negative inertia is $\nu(X)$, independent of $h$. In particular $\nu(X)\ge0$, and $\nu(X)=0$ is exactly the codimension-two numerical Hodge positivity assertion on $X$, for every ample rational $h$.

\paragraph{Cycle conventions.}
All algebraic cycles have rational coefficients. An actual cycle belongs to the free cycle group $Z_i(T)_{\mathbf Q}$; its Chow class belongs to $\mathrm{CH}_i(T)_{\mathbf Q}$, and its numerical class, when $T$ is smooth projective, belongs to $N^{\dim T-i}(T)$. A divisor on a smooth component may also mean an element of $\operatorname{Pic}(T)\otimes\mathbf Q$, represented by a rational Cartier divisor. Restrictions are made on these actual divisors or their Chow classes before numerical passage. For $\ell\ne\operatorname{char}(k)$, the cycle class $\operatorname{cl}_\ell$ takes Chow classes to $\ell$-adic cohomology (with supports when specified). We never use a map from numerical classes to cohomology. Each supported construction below specifies its cycle or Chow representative; equality in a numerical space means equality of all complementary intersection degrees. In particular a vanishing cohomology class of a specified algebraic cycle implies its numerical triviality, but the converse is not assumed.

\paragraph{Proof route.}
The logical dependencies of the main results are given in Table~\ref{tab:proof-route}. The two inequalities in the birational assertion have different proofs.
\begin{table}[H]
\centering
\small
\caption{Logical dependencies of the main theorems (the arguments in this article).}
\label{tab:proof-route}
\begin{tabular}{@{}p{0.22\linewidth}p{0.73\linewidth}@{}}
\toprule
Conclusion & Inputs and location \\
\midrule
Theorem~\ref{thm:transfer}(i) & Chern-class tests, three nested divisor radicals, and corrected middle products in Section~\ref{sec:finite}. \\
Theorem~\ref{thm:transfer}(ii) & The lower bound comes from Section~\ref{sec:exceptional}. For the upper bound \eqref{eq:B1}, Section~\ref{sec:birred} reduces actual support to curves and points; Section~\ref{sec:fibre} detects the curve functionals and transports supported traces; Sections~\ref{sec:presentation} and~\ref{sec:point} give simultaneous divisor presentations, point corrections, and the final sign. \\
Theorem~\ref{thm:common-source} & The generic-degree-one branch of de Jong's curve alteration theorem and the controlled semistable modification in Section~\ref{sec:source}. \\
Theorem~\ref{thm:uniruled} & Both transfer statements applied to that common source, together with the projective-bundle hyperbolic decomposition in Section~\ref{sec:bundle}. \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Transfer of numerical primitive inertia]\label{thm:transfer}
Let $X,Y$ be smooth projective integral fourfolds over the same algebraically closed field.
\begin{enumerate}
\item If $f:Y\to X$ is a surjective generically finite morphism, then $\nu(Y)\ge\nu(X)$. The assertion holds in arbitrary characteristic, including inseparable field extensions.
\item If the field has positive characteristic and $f:Y\to X$ is a projective birational morphism, then $\nu(Y)=\nu(X)$.
\end{enumerate}
More precisely, the orthogonal numerical kernel $\ker(f_*:N^2(Y)\to N^2(X))$ contains a negative definite subspace of dimension $\rho(Y)-\rho(X)$ in the first case. Its negative inertia is exactly this dimension in the second case.
\end{theorem}

We use the term uniruled for an integral projective $n$-fold admitting a dominant rational map $\mathbf P^1\times T\dashrightarrow X$ with $T$ integral projective of dimension $n-1$. We do not impose separability.

\begin{theorem}[Genus-zero common source]\label{thm:common-source}
Let $X$ be an integral projective uniruled $n$-fold over an algebraically closed field of characteristic $p>0$. There are smooth projective integral varieties $B,W$, of dimensions $n-1,n$, and actual morphisms
\begin{equation}
\label{eq:intro-display-03}
 \mathbf P^1\times B\xleftarrow{\ a\ } W\xrightarrow{\ b\ }X
\end{equation}
with $a$ projective birational and $b$ surjective generically finite.
\end{theorem}

\begin{theorem}[Numerical positivity for uniruled fourfolds]\label{thm:uniruled}
Every smooth projective integral uniruled fourfold $X$ over an algebraically closed field of characteristic $p>0$ satisfies $\nu(X)=0$. In particular
\begin{equation}
\label{eq:intro-display-04}
 \deg_X(z^2)>0\qquad (0\ne z\in P_h^2(X))
\end{equation}
for every ample rational divisor $h$. The full signature of $Q_X$ is
$(\dim N^2(X)-\rho(X)+1,\rho(X)-1)$.
\end{theorem}

The birational proof constructs a relative nonnegative space in the numerical kernel using one test for each exceptional prime. Its graph equations reassign actual double surfaces, and its limiting inequalities concern ordinary mixed divisor forms. Neither a resolution of arbitrary fourfolds nor a factorization of arbitrary birational maps into smooth-centre blow-ups is an input. In the genus-zero construction, each base alteration retains the degree-one map to the original generic projective line; the final total-space modification is the specific semistable modification covered by de Jong's theorem.

\subsection{Relationship to the standard conjectures and previous work}
The classical conjectures of Grothendieck and their development by Kleiman concern, among other things, the positivity of the intersection form on primitive algebraic classes in a Weil cohomology theory \cite{Grothendieck,Kleiman}. Here the primitive condition and the nonzero class are both numerical; in particular we do not deduce equality of homological and numerical equivalence. Numerical Hodge positivity for abelian fourfolds is established by Ancona \cite{Ancona}; Ito, Ito and Koshikawa prove a stronger cohomological assertion for squares of K3 surfaces \cite{IIK}. These are important antecedents for other geometric classes. The complex results of Arapura \cite{Arapura,Arapura2} concern motivated cycles, the Lefschetz standard conjecture or the ordinary Hodge conjecture, not the present positive-characteristic numerical sign.

The finite-surjective case of positivity descent follows from the ample pullback and the projection formula; see also Harashita \cite[Lemma 7.1]{Harashita}. The non-finite generically finite case in Theorem~\ref{thm:transfer} has a nef, generally non-ample pullback instead. The polarization-independent numerical signature criterion on fourfolds and the change of negative inertia under a blow-up along a smooth surface are explicit in Vincent Liu \cite[Propositions 14.2 and 14.6]{VLiu}; in particular this smooth-centre case of invariance is already known. Tetsushi Ito \cite[Proposition 3.4 and Corollary 3.6]{Ito2005} uses rescaled intersection matrices in the limit of ample classes near a blow-up polarization, under the stated Lefschetz and Hodge-type hypotheses on the base and centre. We do not claim novelty for that limiting method. Theorem~\ref{thm:transfer} treats arbitrary projective birational morphisms between smooth fourfolds in positive characteristic, without assuming a factorization into blow-ups along smooth centres or assuming middle positivity on the base.

Our normal-crossings calculations are related to the restriction and Gysin forms of Bloch--Gillet--Soul\'e \cite{BGS}, and in particular to their treatment of degenerate fibres and local pairings. The use of such signed forms is classical. We instead control a relative class in a numerical pushforward kernel, including mixed curve and point supports, without assuming the unknown middle-dimensional positivity on the original fourfolds. We use geometric decomposition only to detect the requisite curve functionals, not to declare the corresponding projectors algebraic. The ensuing rational corrections act on actual algebraic cycles.

Recent preprints also bear directly on the scope. Chen \cite[Corollary 9.1]{Chen} states the stronger conclusion of codimension-two numerical positivity in all dimensions at least four, with the corresponding $\ell$-adic equivalence assertion, through a different arithmetic and realization argument. The positivity conclusion of Theorem~\ref{thm:uniruled} is therefore already contained in that publicly stated result. We do not rely on Chen's argument, claim to have verified its full proof, or assert priority for this conclusion. The focus here is the direct relative inertia theorem and its geometric consequence. Pham \cite[Corollary 1.6 and Remark 1.11(3)]{Pham} addresses Tate and standard conjecture D for uniruled varieties, using its Hypothesis 1.1 (divisorial Tate and Frobenius semisimplicity); the general uniruled fourfold assertion of D there is over algebraic extensions of the prime field. These assertions do not themselves establish the numerical sign considered here. Vincent Liu \cite[Theorems 18.5 and 22.14]{VLiu} treats certain fourfold classes by spectral transfer, including smooth cubic fourfolds and specified Fano complete intersections. The present argument uses none of these recent preprints as proof inputs.

The scope of Theorems~\ref{thm:transfer}--\ref{thm:uniruled} is deliberately relative and numerical. We neither prove positivity on a general non-uniruled fourfold nor identify numerical with cohomological equivalence in any realization. Section~\ref{sec:five} establishes a dimension-five boundary showing why an unrestricted extension to uniruled fivefolds would already contain the original problem for every smooth projective fourfold.

\section{Monotonicity under generically finite morphisms}\label{sec:finite}

\subsection{A numerical pushforward vanishing lemma}\label{sec:vanish}

Let \(\pi:W\to V\) be a surjective generically finite morphism of smooth projective integral fourfolds. Write \(h\) for an ample rational divisor on \(V\), \(H=\pi^*h\), and \(a\) for an ample rational divisor on \(W\). Intersection products in this section are products in the rational Chow ring before passage to numerical equivalence. We first construct tests for arbitrary middle classes on \(V\).

\begin{lemma}[Generated bundles with prescribed second Chern classes]\label{lem:chern-tests}
Let \(V\) be smooth projective integral and let \(h=c_1(L)\), where \(L\) is a very ample line bundle. For every \(v\in\mathrm{CH}^2(V)_{\mathbb Q}\), there are globally generated vector bundles \(U^+,U^-\) of a common rank \(r\ge2\) and positive integers \(q,\beta\) such that
\begin{equation}
\label{eq:generically-finite-display-01}
 c_1(U^+)=c_1(U^-)=rq\,h,\qquad
 c_2(U^\pm)=\binom r2q^2h^2\pm\beta v
 \quad\text{in }\mathrm{CH}^*(V)_{\mathbb Q}.
\end{equation}
In particular the coefficient of \(h^2\), the first Chern class and the positive scale of \(v\) are the same for both signs.
\end{lemma}

\begin{proof}
On a smooth projective variety the rational Chern character is an isomorphism
\begin{equation}
\label{eq:generically-finite-display-02}
 \operatorname{ch}:K_0(V)\otimes\mathbb Q
       \xrightarrow{\ \sim\ }\mathrm{CH}^*(V)_{\mathbb Q};
\end{equation}
see \cite[Lemma 42.58.1, Tag 0FEY]{Stacks}. Choose virtual classes \(x^\pm\) with rank zero, first Chern character zero, and second Chern character \(\mp v\). Multiplying both classes by one common positive integer clears the denominators in \(K_0(V)\). Their determinants are then torsion because their first Chern classes vanish in \(\mathrm{CH}^1(V)_{\mathbb Q}=\operatorname{Pic}(V)\otimes\mathbb Q\). Multiplying once more by a common positive integer makes both determinants trivial. We consequently have integral virtual classes, still denoted by \(x^\pm\), with
\begin{equation}
\label{eq:generically-finite-display-03}
 \operatorname{rk}(x^\pm)=0,\qquad
 \det(x^\pm)\simeq\mathcal O_V,\qquad
 \operatorname{ch}_2(x^\pm)=\mp\beta v
\end{equation}
for the same positive integer \(\beta\).

Represent \(x^\pm=[P^\pm]-[R^\pm]\) by differences of vector bundles; the two bundles in each difference have equal rank. Choose one integer \(m\) such that both \((R^\pm)^\vee\otimes L^m\) are globally generated. Dualizing their generating surjections gives exact sequences of vector bundles
\begin{equation}
\label{eq:generically-finite-display-04}
 0\longrightarrow R^\pm\longrightarrow (L^m)^{\oplus n_\pm}
       \longrightarrow W^\pm\longrightarrow0.
\end{equation}
Set \(F^\pm=(P^\pm\oplus W^\pm)\otimes L^{-m}\). In \(K_0(V)\) this gives
\begin{equation}
\label{eq:generically-finite-display-05}
 [F^\pm]-[\mathcal O_V^{\oplus n_\pm}]
       =x^\pm\otimes L^{-m}.
\end{equation}
For a virtual class of rank zero and first Chern character zero, multiplication of its Chern character by \(e^{-mh}\) leaves its degree-two part unchanged. Hence \(F^\pm\) has trivial determinant and
\begin{equation}
\label{eq:generically-finite-display-06}
 \operatorname{ch}_2(F^\pm)=\mp\beta v,
 \qquad c_2(F^\pm)=\pm\beta v,
\end{equation}
where the second equality uses
\(\operatorname{ch}_2=\tfrac12c_1^2-c_2\).

Add trivial summands to obtain bundles \(G^+,G^-\) of one rank \(r\ge2\). This preserves their first and second Chern classes. Choose a common integer \(q>0\) for which \(U^\pm=G^\pm\otimes L^q\) are globally generated. The tensor-product formulas give
\begin{equation}
\label{eq:generically-finite-display-07}
 c_1(U^\pm)=rq\,h,\qquad
 c_2(U^\pm)=c_2(G^\pm)+(r-1)qh\,c_1(G^\pm)
                  +\binom r2q^2h^2.
\end{equation}
Since \(c_1(G^\pm)=0\), these are the asserted identities. No effectiveness or sign assumption on \(v\) was used.
\end{proof}

\begin{lemma}[Numerical pushforward vanishing]\label{lem:pushforward}
Suppose \(aH^3>0\) and \(H^2aD=HaD^2=0\), where \(D\in N^1(W)_{\mathbb Q}\). Then
\begin{equation}
\label{eq:generically-finite-display-08}
                    \pi_*(aD)=0\quad\text{in }N^2(V)_{\mathbb Q}.
\end{equation}
There is no assumption on \(\pi_*D\).
\end{lemma}

\begin{proof}
Replacing \(h\) by a positive integral multiple preserves the hypotheses, so assume that it is the class of a very ample line bundle. Choose a rational basis of \(N^2(V)\), and choose Chow lifts \(v_j\in\mathrm{CH}^2(V)_{\mathbb Q}\) of its elements. Lemma~\ref{lem:chern-tests} gives globally generated bundles \(U_j^\pm\) with
\begin{equation}
\label{eq:generically-finite-display-09}
 c_1(U_j^\pm)=t_jh,\qquad
 c_2(U_j^\pm)=\alpha_jh^2\pm\beta_jv_j,
 \qquad t_j,\beta_j>0,
\end{equation}
where \(t_j,\alpha_j,\beta_j\) agree for the two signs.

Fix one of these bundles \(U\), and choose a generating sequence
\begin{equation}
\label{eq:generically-finite-display-10}
 0\longrightarrow K_U\longrightarrow\mathcal O_V^{\oplus N}
                  \longrightarrow U\longrightarrow0.
\end{equation}
Extra zero generators may be added to ensure \(s=\operatorname{rk}(K_U)>0\). Put \(Q=K_U^\vee\). The dual sequence shows that \(Q\) is globally generated, and the Chern class identities are
\begin{equation}
\label{eq:generically-finite-display-11}
 c_1(Q)=c_1(U),\qquad c_2(Q)=c_1(U)^2-c_2(U).
\end{equation}
Let \(p:\mathbf P_W(\pi^*Q)\to W\) be the projective bundle of one-dimensional quotients, and let \(\xi=c_1(\mathcal O(1))\). Its total space is smooth projective of dimension \(s+3\), and \(\xi\) is nef. The projective bundle formula, with this quotient convention, gives the following identities in the Chow ring of \(W\):
\begin{equation}
\label{eq:generically-finite-display-12}
 \begin{aligned}
 p_*\xi^{s-1}&=1,\\
 p_*\xi^s&=\pi^*c_1(Q)=t_jH,\\
 p_*\xi^{s+1}&=\pi^*\bigl(c_1(Q)^2-c_2(Q)\bigr)
                       =\pi^*c_2(U).
 \end{aligned}
\end{equation}

On this projective bundle consider the divisor form
\begin{equation}
\label{eq:generically-finite-display-13}
 \mathcal B(L_1,L_2)=\deg\bigl(p^*a\,\xi^sL_1L_2\bigr).
\end{equation}
Its weight has the required degree \(s+1\) and consists of nef factors. Approximate all these factors by ample rational divisors and apply the mixed divisor index theorem \cite[Proposition 2.9 and Lemma 2.10]{Hu}. By continuity, \(\mathcal B\) has at most one positive direction. With \(\widehat H=p^*H\) and \(\widehat D=p^*D\), the first two pushforward formulas show that
\begin{equation}
\label{eq:generically-finite-display-14}
 \begin{aligned}
 \mathcal B(\widehat H,\widehat H)&=t_j aH^3>0,\\
 \mathcal B(\widehat H,\widehat D)&=t_j aH^2D=0,\\
 \mathcal B(\widehat D,\widehat D)&=t_j aHD^2=0.
 \end{aligned}
\end{equation}
The perpendicular to a positive vector for a form with at most one positive direction is negative semidefinite. A vector of square zero in that perpendicular belongs to its radical by the semidefinite Cauchy--Schwarz inequality; it also pairs to zero with the positive vector, and hence with the whole space. Applying this observation to \(\widehat D\), and then testing against \(\xi\), gives
\begin{equation}
\label{eq:generically-finite-display-15}
 0=\mathcal B(\widehat D,\xi)
   =\deg_W\bigl(aD\,\pi^*c_2(U)\bigr)
   =\deg_V\bigl(\pi_*(aD)c_2(U)\bigr).
\end{equation}
Use both signs for \(U_j^\pm\) and subtract. For every \(j\) we obtain
\begin{equation}
\label{eq:generically-finite-display-16}
                       2\beta_j\deg_V\bigl(\pi_*(aD)v_j\bigr)=0.
\end{equation}
These \(v_j\) represent a basis of the full numerical middle space. Thus the last equations prove numerical vanishing against every middle class, not merely against products of divisors. All tests are defined over \(\mathbb Q\), and no sign of the middle pairing on \(V\) has been assumed.
\end{proof}

\subsection{The nested divisor forms}\label{sec:nested}

Write \(d=[k(W):k(V)]>0\), including its inseparable factor, and set
\begin{equation}
\label{eq:generically-finite-display-17}
 K=\ker\bigl(\pi_*:N^2(W)\to N^2(V)\bigr),\qquad
 N=\ker\bigl(\pi_*:N^1(W)\to N^1(V)\bigr).
\end{equation}
Push--pull on the smooth varieties gives \(\pi_*\pi^*=d\), so
\(\dim N=\rho(W)-\rho(V)\). The space \(N\) includes all trace-zero divisor classes; for a non-birational morphism it need not be spanned by exceptional divisors.

On \(N^1(W)\) consider
\begin{equation}
\label{eq:generically-finite-display-18}
 G_0(D,T)=H^2DT,\qquad G_1(D,T)=HaDT,\qquad G_2(D,T)=a^2DT.
\end{equation}
Each has at most one positive direction by the mixed divisor index theorem and ample approximation. All three have a positive vector \(H\): indeed \(H^4=dh^4>0\), and \(a-\delta H\) is ample for sufficiently small rational \(\delta>0\), giving \(aH^3>0\) and \(a^2H^2>0\). The ordinary ample divisor index further says that \(G_2\) is nondegenerate of signature \((1,\rho(W)-1)\).

Define the rational subspaces
\begin{equation}
\label{eq:generically-finite-display-19}
        N_0=\operatorname{rad}(G_0|_N),\qquad
        N_1=\operatorname{rad}(G_1|_{N_0}).
\end{equation}
The whole-space radical observation in the preceding proof applies successively as follows.

First, \(G_0(H,D)=H^3D=h^3\pi_*D=0\) for \(D\in N\), so \(G_0|_N\le0\). If \(D\in N_0\), then \(G_0(D,D)=0\); since it is also perpendicular to the positive vector \(H\), it belongs to the radical of \(G_0\) on all of \(N^1(W)\). In particular
\begin{equation}
\label{eq:generically-finite-display-20}
                         H^2aD=0.
\end{equation}
Thus \(N_0\) is perpendicular to \(H\) for \(G_1\), and \(G_1|_{N_0}\le0\). If \(D\in N_1\), the same argument places it in the whole-space radical of \(G_1\). Taking its pairing with \(a\) gives \(Ha^2D=0\). Consequently \(N_1\) is perpendicular to the positive vector \(H\) for the nondegenerate form \(G_2\), and
\begin{equation}
\label{eq:generically-finite-display-21}
                  G_2(D,D)<0\qquad(0\ne D\in N_1).
\end{equation}
Moreover every rational \(D\in N_1\) satisfies the hypotheses of Lemma~\ref{lem:pushforward}, whence
\begin{equation}
\label{eq:M1}
 aH^3>0,\quad H^2aD=HaD^2=0
 \quad\Longrightarrow\quad
 \pi_*(aD)=0\text{ in }N^2(V).                         
\end{equation}
Rational bases suffice here: the forms and radicals are defined over \(\mathbb Q\), and all statements about inertia are obtained by extending these finite-dimensional spaces to \(\mathbb R\).

\subsection{Corrected middle classes and the negative subspace}\label{sec:corrected}

Choose rational complements
\begin{equation}
\label{eq:generically-finite-display-23}
 N=U_0\oplus N_0,\qquad N_0=U_1\oplus N_1,
 \qquad U_2=N_1.
\end{equation}
For \(D\in N\) and positive rational \(\epsilon\), define the numerical middle class
\begin{equation}
\label{eq:generically-finite-display-24}
 w_\epsilon(D)=(H+\epsilon a)D
                 -\frac{\epsilon}{d}\pi^*\pi_*(aD).
\end{equation}
It is represented by a rational algebraic cycle: choose Cartier representatives of the divisors and Chow representatives of the indicated pushforward and pullback. Its numerical pushforward vanishes because \(\pi_*(HD)=h\pi_*D=0\) and \(\pi_*\pi^*=d\); thus \(w_\epsilon(D)\in K\).

The operator \(d^{-1}\pi^*\pi_*\) on \(N^2(W)\) is a self-adjoint projection for \(Q_W\). Applying it to \((H+\epsilon a)D\), or expanding directly by the projection formula, gives
\begin{equation}
\label{eq:M2}
\begin{split}
 Q_W\bigl(w_\epsilon(D),w_\epsilon(T)\bigr)
  ={}&G_0(D,T)+2\epsilon G_1(D,T)\\
    &+\epsilon^2\left(
       G_2(D,T)-d^{-1}Q_V\bigl(\pi_*(aD),\pi_*(aT)\bigr)
                   \right).
\end{split}
\end{equation}
The entire parenthesis is multiplied by \(\epsilon^2\). Its downstairs term has no known sign on arbitrary middle classes. By \eqref{eq:M1}, however, that term is zero if either entry lies in \(U_2\).

Fix rational bases of \(U_0,U_1,U_2\), and scale their images under \(w_\epsilon\) by \(1,\epsilon^{-1/2},\epsilon^{-1}\), respectively, when computing the real Gram matrix. The limiting diagonal blocks are
\begin{equation}
\label{eq:generically-finite-display-26}
                G_0|_{U_0},\qquad 2G_1|_{U_1},\qquad G_2|_{U_2}.
\end{equation}
Each nonempty block is strictly negative definite by the definitions of the successive radicals. In the last block the use of \eqref{eq:M1} is essential. For completeness, the off-diagonal orders after rescaling are
\begin{table}[H]
\centering
\caption{Off-diagonal block orders from rescaling and radical vanishings in this proof.}
\label{tab:block-orders}
\(\begin{array}{c|ccc}
\text{block}&01&02&12\\ \hline
\text{order}&O(\epsilon^{1/2})&O(\epsilon)&O(\epsilon^{1/2}).
\end{array}\)
\end{table}
Indeed \(G_0\) vanishes whenever one entry belongs to \(N_0\), and \(G_1\) vanishes whenever one entry belongs to \(N_1\), in both cases on the whole divisor space. This proves convergence to a strictly negative definite block diagonal form. If a block is empty, omit it; if all blocks are empty, the required negative subspace is the zero space. For sufficiently small positive rational \(\epsilon\), the unscaled images of the chosen rational bases are therefore independent and span a negative definite subspace of \(K\) of dimension \(\rho(W)-\rho(V)\).

Finally, projection and push--pull give the orthogonal decomposition
\begin{equation}
\label{eq:generically-finite-display-28}
 N^2(W)=\pi^*N^2(V)\perp K,
 \qquad Q_W(\pi^*z,\pi^*w)=dQ_V(z,w).
\end{equation}
Here the pullback summand is nondegenerate by numerical duality on \(V\); every class \(u\) decomposes as \(d^{-1}\pi^*\pi_*u\) plus a class in \(K\). Thus
\begin{equation}
\label{eq:generically-finite-display-29}
 n_-(Q_W)-n_-(Q_V)=n_-(Q_W|_K)
                 \ge\rho(W)-\rho(V),
\end{equation}
and hence \(\nu(W)\ge\nu(V)\). This proves the first assertion of Theorem~\ref{thm:transfer}, for arbitrary characteristic and arbitrary positive generic degree.

\subsection{An exceptional-divisor matrix}\label{sec:exceptional}

\begin{lemma}[Strict exceptional matrix]\label{lem:exceptional-matrix}
Fix \(t\in\{0,1,2\}\), and let \(E_1,\ldots,E_r\) be distinct prime divisors on \(W\) with \(\dim\pi(E_i)=t\). If the list is nonempty, the real symmetric matrix
\begin{equation}
\label{eq:generically-finite-display-30}
                        M_t=(H^ta^{2-t}E_iE_j)_{i,j=1}^r
\end{equation}
is strictly negative definite.
\end{lemma}

\begin{proof}
Put \(\mu=H^ta^{2-t}\). The divisor form \((D,T)\mapsto\mu DT\) has at most one positive direction and \(\mu H^2>0\), as above. Since \(H|_{E_i}\) comes from a variety of dimension \(t\), the projection formula gives \(\mu HE_i=0\). Thus \(M_t\) is negative semidefinite. For \(i\ne j\), the Cartier intersection \(E_iE_j\) is effective; intersection with the nef factors of \(\mu\) shows that the off-diagonal entries are nonnegative.

Suppose \(x\ne0\) and \(x^{\mathsf T}M_tx=0\). Replacing the entries of \(x\) by their absolute values can only increase this quadratic value. Negative semidefiniteness therefore forces the new value also to be zero. The effective nonzero real divisor cycle
\(D=\sum_i|x_i|E_i\) satisfies \(\mu D^2=\mu DH=0\). The whole-space radical argument then implies \(\mu Da=0\). On the other hand,
\begin{equation}
\label{eq:generically-finite-display-31}
                          H^ta^{3-t}E_i>0
\end{equation}
for every \(i\): the top power of \(a\) has positive degree on the generic fibre of \(E_i\to\pi(E_i)\), and \(h^t\) has positive degree on its image, with the positive field degrees included. Hence \(\mu Da>0\), a contradiction.
\end{proof}

For a list containing exceptional images of different dimensions \(t_i\in\{0,1,2\}\), scale \(w_\epsilon(E_i)\) by \(\epsilon^{-(2-t_i)/2}\). A term containing \(H^s\) in \((H+\epsilon a)^2E_iE_j\) vanishes for \(s>\min(t_i,t_j)\), by restriction to the corresponding image. Thus every rescaled cross-block term is \(O(\epsilon^{|t_i-t_j|/2})\). Also \(\pi_*(aE_i)=0\) whenever \(t_i\le1\), since this is the pushforward of a surface cycle whose image has dimension at most one. The correction in \eqref{eq:M2} is consequently zero unless both dimensions are two, in which case it remains \(O(\epsilon^2)\). The limit is
\begin{equation}
\label{eq:generically-finite-display-32}
                       \operatorname{diag}(M_2,2M_1,M_0),
\end{equation}
with absent blocks omitted. Lemma~\ref{lem:exceptional-matrix} proves that these corrected middle classes are independent and negative definite for small \(\epsilon\). This argument will supply the exact exceptional lower bound in the birational case. For a general generically finite morphism it is the full trace-zero space \(N\), handled in Sections~\ref{sec:nested}--\ref{sec:corrected}, that gives the Picard-number difference.

\section{Weighted normal-crossings forms}\label{sec:snc}

Let \(V\) be a smooth projective integral fourfold over an algebraically closed field of arbitrary characteristic. Fix a rational divisor \(H\). Suppose \begin{equation}
\label{eq:S1}
 E=\sum_{i=1}^r F_i,\qquad F_i=m_iY_i,\qquad B=-E,
 \qquad m_i\in\mathbb Q_{>0} .                                  
\end{equation} has simple normal crossings support, with distinct smooth integral prime divisors \(Y_i\). Let \(j_i:Y_i\hookrightarrow V\). Use \(F_i d_i\) as shorthand for \(m_i j_{i*}d_i\), where \(d_i\) is an actual rational Cartier divisor class on \(Y_i\). In intersections containing a stratum, all divisors on larger spaces are restricted to it. A zero-dimensional product denotes its degree. All graphs below allow parallel edges.

We use the following bilinear and graph identities for actual divisor presentations of supported cycles. They do not require the divisor weight H to be ample.

\subsection{The bilinear identity}\label{sec:snc2}

Choose an orientation on each connected component \(S_e\) of a nonempty \(Y_i\cap Y_j\), say \(e:i\to j\) for \(i<j\). It is a smooth integral projective surface by the SNC hypothesis. On \(Y_i\), let \([S_e]_i\) denote its divisor. Write \(w_e=m_i m_j\). For \(d=(d_i)_i\) let \begin{equation}
\label{eq:snc-display-02}
 (\partial d)_e=d_i|_{S_e}-d_j|_{S_e},\qquad
 r_e(d)=w_e H|_{S_e}(\partial d)_e .
\end{equation} The notation \(\partial d\) uses restriction, not a differential on numerical cycles on \(V\). At a vertex, use the outgoing sign \(\epsilon_{ie}=1\) at the tail and \(-1\) at the head, zero elsewhere. For \(z=\sum F_i d_i\) and \(w=\sum F_i b_i\), the self-intersection formula for a Cartier divisor and ordinary transverse intersection give \begin{equation}
\label{eq:S2}
 zw=-\sum_i m_i \deg_{Y_i}(B d_i b_i)
     -\sum_e w_e\deg_{S_e}((\partial d)_e(\partial b)_e).           
\end{equation} Indeed the diagonal term before substitution is \(m_i^2\deg_{Y_i}(Y_i|_{Y_i}\,d_i b_i)\). Insert \begin{equation}
\label{eq:snc-display-04}
 m_iY_i|_{Y_i}=-B|_{Y_i}-\sum_{j\ne i}m_jY_j|_{Y_i}
\end{equation} and combine the two off-diagonal terms on each surface. Applying the bilinear identity with \(w=H F_i\) yields \begin{equation}
\label{eq:S3}
 H F_i z=-m_i\deg_{Y_i}(H B d_i)-\sum_e\epsilon_{ie} r_e(d).        
\end{equation}

\subsection{Reallocation of double surfaces}\label{sec:snc3}

Let \(t=(t_e)\) be arbitrary rational scalars. For a vertex i incident to e, let \(j(e,i)\) be the other end, and define \begin{equation}
\label{eq:snc-display-06}
 u_i(t)=\sum_{e\ni i} m_{j(e,i)}\,\epsilon_{ie}t_e[S_e]_i .
\end{equation} On \(V\) the coefficient of \([S_e]\) in \(\sum F_i u_i(t)\) is \(m_i m_j(t_e-t_e)=0\). This is cancellation of actual cycles. Hence \(d\mapsto d+u(t)\) does not change z. Put \(L t=r(u(t))\). For any scalars s, \begin{equation}
\label{eq:S4}
 s^{\mathsf T}L t=\sum_i m_i\deg_{Y_i}(H u_i(s)u_i(t)).              
\end{equation} In particular L is symmetric. A triple curve \(C\) is a connected component of \(Y_i\cap Y_j\cap Y_k\) with \(i<j<k\). It lies in exactly one double component for each pair. Write \(t_{ij}(C)\) for the scalar of that edge, with \(t_{ji}(C)=-t_{ij}(C)\). Let \begin{equation}
\label{eq:snc-display-08}
 \tau_C(t)=t_{ij}(C)+t_{jk}(C)+t_{ki}(C).
\end{equation} Then \begin{equation}
\label{eq:S5}
 t^{\mathsf T}L t=
 -\sum_e w_e\deg_{S_e}(HB)t_e^2
 -\sum_C m_i m_j m_k\deg_C(H)\,\tau_C(t)^2.                       
\end{equation}

To verify every coefficient, the self-intersection of \(S_e\) on \(Y_i\) uses \(Y_j|_{S_e}\), because different connected components of the same double intersection are disjoint. The two diagonal terms of \eqref{eq:S4} at e therefore have sum \begin{equation}
\label{eq:snc-display-10}
 m_i m_j t_e^2 \deg_{S_e}\bigl(H(m_jY_j+m_iY_i)\bigr)
 =-w_e t_e^2\deg_{S_e}(HB)
  -\sum_{k\ne i,j}m_im_jm_k t_e^2\deg_{S_e}(H Y_k).
\end{equation} For a fixed C put \(a=t_{ij}(C), b=t_{jk}(C), c=t_{ki}(C)\). The last sums over the three incident double surfaces contribute \(-m_i m_j m_k\deg_C(H)(a^2+b^2+c^2)\). Cross terms in \eqref{eq:S4} at vertices i, j and k are, after removal of the same weight, \(2a(-c),2(-a)b,2(-b)c\), respectively. Their total with the diagonals is \(-(a+b+c)^2\). Every intersection of distinct incident edge divisors with different second ends is accounted for by its triple curves, with multiplicity one. No fourfold point term occurs since \eqref{eq:S4} includes only two divisor classes on the threefold before the H cut. This proves \eqref{eq:S5} in any characteristic, with all coefficients taken over \(\mathbb Q\).

\section{The birational kernel: reduction to curve supports}\label{sec:birred}

\subsection{One test per exceptional prime}\label{sec:birred1}

Let \(f:Y\to X\) be a projective birational morphism of smooth projective integral fourfolds over an algebraically closed field of positive characteristic. Write \begin{equation}
\label{eq:birational-support-display-01}
 K=\ker(f_*:N^2(Y)_{\mathbb Q}\to N^2(X)_{\mathbb Q}),\qquad
 \nu(X)=n_-(N^2(X),\deg zw)-\rho(X)+1 ,
\end{equation} where an inertia index is computed after extending scalars to the reals. Let \(E_1,\ldots,E_r\) be all exceptional prime divisors on Y. Fix integral ample \(h,a\) on X and Y respectively and write \(H_Y=f^*h\). We will prove the following relative assertion \begin{equation}
\label{eq:B1}
 \left.
 \begin{array}{cl}
 z\in K,& z H_Y E_i=0\quad(\dim f(E_i)>0),\\
          & z a E_i=0\quad(\dim f(E_i)=0)
 \end{array}\right\}
 \quad\Longrightarrow\quad z^2\ge0 .                               
\end{equation} All zero-dimensional products denote degrees. There is one scalar test per exceptional prime, including all divisors over a common image.

Indeed \eqref{eq:B1} gives \(n_-(K)\le r\), since the test space is rational of codimension at most r and a rational quadratic inequality extends by density. Conversely Section~\ref{sec:exceptional} gives r independent negative directions in K by the weighted exceptional matrices. A divisor class modulo pullback is represented by exceptional primes, since X is smooth and f is an isomorphism in codimension one on X. Independence of the exceptional divisor classes also follows from the independence of the corrected middle directions in Section~\ref{sec:exceptional}, which depend linearly on the divisor before the nonzero rescaling. Thus \(r=\rho(Y)-\rho(X)\). Projection and push-pull give \begin{equation}
\label{eq:birational-support-display-03}
             N^2(Y)=f^*N^2(X)\perp K.
\end{equation} These facts turn \eqref{eq:B1} into \(\nu(Y)=\nu(X)\).

The exceptional set is the support of an effective divisor \(E=\sum_i n_i E_i\) with positive integral coefficients and \(-E\) relatively ample, by the following argument. For example take a general sufficiently very ample A on Y avoiding all exceptional primes as components and use \(E=f^*f_*A-A\). Each positive-dimensional fibre of f meets A, hence each exceptional image lies in the support of \(f_*A\), giving the strictly positive coefficients. Every contracted curve lies in E since otherwise its intersection with E would be nonnegative. The fibres are connected by normality of X and Stein factorization. Proper quasi-finiteness near a zero-dimensional fibre gives an isomorphism there by normality. Hence \begin{equation}
\label{eq:birational-support-display-04}
              f^{-1}f(|E|)=|E|
\end{equation} and f is an isomorphism away from these sets. If there are no exceptional primes, f is an isomorphism and \eqref{eq:B1} is empty.

\subsection{An actual support in dimension at most one}\label{sec:birred2}

\begin{lemma}[Actual support reduction]\label{lem:curve-support}
Every \(z\in K\) has a representative in \(Z_2(Y)_{\mathbb Q}\) supported over a finite union of curves and points in \(f(|E|)\). Its proper pushforward is zero as a cycle. No test from \eqref{eq:B1} is needed for this construction.
\end{lemma}

\begin{proof}
First choose a Chow lift of z and subtract the pullback of its Chow pushforward. This leaves its numerical class unchanged by the hypothesis on z and the projection formula. It restricts to zero on the isomorphism open by definition. Localization therefore gives an actual rational surface cycle T on \(|E|\). Its pushforward as a cycle has the form \(\sum_S c_S[S]\) over the distinct two-dimensional exceptional images. The sum is numerically zero, though the coefficients need not individually vanish.

For each such S choose the supported pullback of \([S]\) in \(\mathrm{CH}_2(f^{-1}S)_{\mathbb Q}\) given by the refined pullback for the morphism between smooth varieties, defined through the graph and the smooth product projection. Its image on Y is \(f^*[S]\), and it pushes to \([S]\) in \(\mathrm{CH}_2(S)\). For the latter identity one can use the operational class of \(S\hookrightarrow X\) with supports on the smooth base and compatibility of its evaluation with proper pushforward. Equivalently it follows by the graph construction and the projection formula for the bivariant pullback of the diagonal of X. Even just computing the pushforward on X suffices here. It is \([S]\) by push-pull, and the map from the one-dimensional \(\mathrm{CH}_2(S)_{\mathbb Q}\) is injective because \(h^2 S>0\). Subtract these cycles with coefficients \(c_S\) from T. This changes its numerical class by zero and makes every coefficient in the actual pushforward zero.

At the generic point of S, base change to the spectrum of the two-dimensional regular local ring of X. The base-changed source is a regular integral surface, being obtained by localization from Y and having dimension two by the dimension formula. A proper birational morphism between these regular Noetherian surfaces is a succession of closed point blowups, by \cite[Lemma 54.17.1, Tag 0C5R]{Stacks}. The closed fibre has degree-injective rational Chow group of zero cycles over \(k(S)\). To see this, use the successive blowups. Every exceptional curve is a projective line over its own finite residue extension. The strict transforms of previous smooth curves are isomorphic to them, because blowing up a point on a regular curve is trivial. The reduced fibre is connected, and each adjacent pair shares a closed point of positive degree. After rational coefficients, the one-dimensional groups of the component projective lines therefore all have proportional images in the Chow group of the fibre. They generate that group, and the degree map is nonzero. This argument allows inseparable residue extensions.

The chosen cycle restricts to degree zero on this fibre, so it vanishes in its rational Chow group. Spread the finite rational equivalence over a dense open of S, or take closures of the curves and their rational functions. The resulting difference is supported over proper closed subsets of S. Repeat for each of the finitely many S, excluding other images from the generic opens. This proves the asserted support reduction. It uses resolution only in dimension two.
\end{proof}

\subsection{Spreading only the marked intersections}\label{sec:birred3}

\begin{lemma}[Spreading finite marked data]\label{lem:marked-spread}
If \eqref{eq:B1} holds over \(\overline{\mathbb F}_p\) for the actual representatives furnished by Lemma~\ref{lem:curve-support}, it holds over every algebraically closed field of characteristic \(p\).
\end{lemma}
\begin{proof}
The reduction uses finitely many actual cycles and tests. Choose a finitely generated subfield of the ground field over the prime field, enlarging it by a finite extension if necessary so that the marked geometrically integral data descend, and spread the finite data. Spread the morphism, the smooth projective source and target, the ample classes, the finitely many exceptional primes and their images, the positive combination E, the isomorphism over the complement, and the marked cycle with the curve and point supports. Take a smooth integral base of finite type over \(\mathbb F_p\) after shrinking. By further shrinking keep the geometric fibres of the smooth projective varieties integral of the required dimensions. Keep all marked prime and image families flat with geometrically integral fibres of fixed dimensions and primes pairwise distinct. Containment conditions and dominance onto the marked images persist after shrinking by properness and constructibility. Keep the open isomorphism and the equality of the exceptional support with its inverse image. Hence there are no unlisted exceptional primes in these fibres. Relative ampleness of the chosen classes is available after shrinking. The marked surface families can similarly be kept flat, supported above the marked curves or points.

The marked cycle pushes to zero as a cycle on each such fibre by its support dimension. Its square and the displayed scalar tests are constant by proper pushforward of intersections on the smooth total source to codimension zero on the base and refined restriction to a fibre. Flatness of the marked families identifies the restrictions with their fibre cycles. Thus a proof over a geometric closed fibre gives exactly \eqref{eq:B1} at the original geometric generic field. In particular this step does not assert that arbitrary numerical triviality is preserved by specialization.
\end{proof}

\section{Fibre tests and supported pullbacks}\label{sec:fibre}

\subsection{Generization kernels detected by actual exceptional tests}\label{sec:fibre1}

In Sections~\ref{sec:fibre1}--\ref{sec:point4} we work over
\(k=\overline{\mathbb F}_p\), as permitted by the finite marked specialization in Section~\ref{sec:birred3}. That reduction concerns the actual supported cycle and its finitely many intersection numbers; the final birational theorem retains its original arbitrary algebraically closed positive-characteristic ground field. Fix one prime \(\ell\ne p\) and put \(\Lambda=\overline{\mathbb Q}_\ell\).

We use the morphism \(f:Y\to X\), the ample divisors \(h,a\), the pullback \(H_Y=f^*h\), and the exceptional support \(|E|\) from Section~\ref{sec:birred}. Fix an integral curve \(C\) occurring among the images of the actual supported surface cycle constructed there. Write \(c\) for its generic point, choose a geometric generic point \(\bar c\), and put
\begin{equation}
\label{eq:fibre-trace-display-01}
 F=Y_{\bar c},\qquad
 G_C=\operatorname{Gal}\bigl(k(C)^{\mathrm{sep}}/k(C)\bigr),
 \qquad A_f(C)=H^2(F,\Lambda(1)).
\end{equation}
Cohomology is unchanged by passing to the reduction of a fibre. Multiplicities are nevertheless retained when defining its algebraic cycles.

Let \(\mathcal G_C\) be the collection of all geometric generizations from \(\bar c\) to geometric generic points \(\bar s\) of the integral surface components \(S\) of \(f(|E|)\) that contain \(C\). Every local branch is included. Proper base change identifies the associated maps with stalk maps of the ordinary constructible sheaf \(R^2f_*\Lambda(1)\). Define the \(G_C\)-stable subspace
\begin{equation}
\label{eq:fibre-trace-display-02}
 J_f(C)=\bigcap_{\gamma\in\mathcal G_C}\ker(\operatorname{gen}_\gamma)
       =\ker\left(
          A_f(C)\longrightarrow
          \prod_{\gamma:\bar c\rightsquigarrow\bar s}
                     H^2(Y_{\bar s},\Lambda(1))
              \right).
\end{equation}
If there is no such surface, the intersection of kernels is all of \(A_f(C)\). The branch maps are part of the definition; one chosen generization to each surface would not suffice in general.

For a proper geometric fibre \(T\), write
\(H_2(T)=H^2(T,\Lambda(1))^\vee\). This notation denotes the finite-dimensional dual vector space. An integral proper curve \(R\subset T\) defines an element by restricting to its normalization and applying its degree-two trace. Extend this construction linearly to rational curve cycles. For an actual surface cycle \(z\) supported over finitely many curves and points, let \(z_{\bar c}\) be the curve cycle obtained from the summands dominating \(C\) by taking their generic fibres and extending the field, with all field-extension multiplicities. Denote its functional by
\begin{equation}
\label{eq:fibre-trace-display-03}
                  \lambda_{z,C}=[z_{\bar c}]\in H_2(F).
\end{equation}
Here \(z\) is the chosen actual cycle; its intersection numbers depend only on its numerical class, whereas \(\lambda_{z,C}\) uses this fixed representative.

\begin{lemma}[Detection at a curve generic point]\label{lem:curve-detection}
In the preceding setting, let \(E_1,\ldots,E_b\) be precisely the exceptional prime divisors with image \(C\). There is an isomorphism of geometric \(G_C\)-representations
\begin{equation}
\label{eq:fibre-trace-display-04}
                         J_f(C)\simeq H^4(F,\Lambda(2)).
\end{equation}
The space on the right is the permutation representation on the two-dimensional geometric components of \(F\). In particular
\begin{equation}
\label{eq:fibre-trace-display-05}
                       \dim_\Lambda(J_f(C)^\vee)^{G_C}=b.
\end{equation}
If an actual rational surface cycle \(z\), supported over the marked curves and points, satisfies
\begin{equation}
\label{eq:fibre-trace-display-06}
                         \deg_Y(H_YzE_j)=0
                         \qquad(1\le j\le b),
\end{equation}
then \(\lambda_{z,C}\) annihilates \(J_f(C)\). Consequently the curve tests in \eqref{eq:B1} imply this annihilation for every marked curve \(C\).
\end{lemma}

\begin{proof}
\emph{Perverse degrees and all surface branches.}
All the finite geometric data descend to a finite field. Apply the geometric decomposition theorem and relative hard Lefschetz to
\begin{equation}
\label{eq:fibre-trace-display-07}
                         K_f=Rf_*\Lambda_Y[4](2).
\end{equation}
The inputs are the projectivity of \(f\) and the pure shifted constant sheaf on its smooth source; see \cite[Theorems 3.1.8, 3.1.10 and 3.1.11]{dCM}. We use a decomposition in the geometric constructible derived category after base change to \(k\). These are maps of geometric sheaves, so their restrictions to the generic point of \(C\) are \(G_C\)-equivariant. An arithmetic Frobenius-equivariant splitting is not asserted or needed.

Our convention is
\begin{equation}
\label{eq:fibre-trace-display-08}
             K_f\simeq\bigoplus_j {}^p\!H^j(K_f)[-j].
\end{equation}
On a smooth open of a support of dimension \(s\), an intersection complex has the form \(L[s]\); its occurrence in perverse degree \(j\) therefore contributes in ordinary degree \(j-s\). Since \(f\) is birational with smooth target, it is an isomorphism away from a subset of dimension at most two. Its sole full-support summand is \(\Lambda_X[4](2)\), and there are no divisor-support summands. The relevant bounds are
\begin{table}[H]
\centering
\caption{Support strata and possible degrees in the decomposition (calculated from the fibre bounds).}
\label{tab:generic-fibre-degrees}
\(\begin{array}{c|c|c|c}
 \text{support}&\text{generic fibre dimension at most}
     &\text{ordinary degree}&\text{allowed }j\\ \hline
 X&0&j-4&0\\
 S\text{ a surface}&1&j-2&0\\
 C\text{ a curve}&2&j-1&-1,0,1.
\end{array}\)
\end{table}
For example, at a surface generic point the fibre has cohomology only through degree two, so \(K_f\) has stalk cohomology only through degree \(-2\), giving \(j\le0\). Relative hard Lefschetz pairs perverse degrees \(j\) and \(-j\) on each support and gives \(j=0\). The same argument at a curve generic point gives \(j\le1\) and then \(-1\le j\le1\). Supports of dimension zero are invisible at \(\bar c\).

The ordinary degree \(-2\) stalk of \(K_f\) at \(\bar c\) consists of the lowest cohomology sheaves of the surface intersection complexes and the perverse-degree \(-1\) contribution supported on \(C\). For a surface intersection complex \(\operatorname{IC}_S(L)\), its lowest ordinary cohomology sheaf injects into \(j_*L\), where \(j\) is a dense smooth open of \(S\) on which \(L\) is defined. One can see the required injectivity at a boundary curve directly: a nonzero kernel there, after shrinking to its smooth generic open, would give a nonzero map
\begin{equation}
\label{eq:fibre-trace-display-10}
                    T[2]\longrightarrow\operatorname{IC}_S(L)
\end{equation}
by lowest-degree truncation, with \(T\) a local system supported on that curve. But \(T[1]\) is perverse, so the source is a perverse sheaf shifted by one; the perverse t-structure forbids this map to a perverse sheaf. Thus the lowest surface sheaf is detected by its geometric generic branches. Taking all maps in \(\mathcal G_C\) detects the whole surface contribution. The curve-supported contribution, on the other hand, has zero generizations to those surfaces.

Let \(L_{-1}\) and \(L_1\) denote the generic local systems of the curve-supported parts of \({}^p\!H^{-1}(K_f)\) and \({}^p\!H^1(K_f)\). The preceding analysis and proper base change identify
\begin{equation}
\label{eq:fibre-trace-display-11}
                        J_f(C)(1)=L_{-1}.
\end{equation}
In ordinary degree zero at \(\bar c\), only the perverse-degree \(+1\) curve term occurs. Indeed the ordinary degree-zero sheaf of a perverse sheaf has zero-dimensional support, which excludes the unshifted surface terms there. Therefore
\begin{equation}
\label{eq:fibre-trace-display-12}
                        L_1=H^4(F,\Lambda(2)).
\end{equation}
With \(\eta=c_1(a)\), relative hard Lefschetz gives
\begin{equation}
\label{eq:fibre-trace-display-13}
              \eta:{}^p\!H^{-1}(K_f)
                       \xrightarrow{\ \sim\ }{}^p\!H^1(K_f)(1).
\end{equation}
On the curve terms it identifies \(L_{-1}\) with \(L_1(1)\), and hence identifies \(J_f(C)\) with \(H^4(F,\Lambda(2))\). The isomorphism is used only as an isomorphism of geometric representations. Its construction supplies no algebraic projector. Equivalently one may omit the displayed top Tate twist when discussing this particular \(G_C\), since \(k\) contains all roots of unity of order prime to \(p\).

\emph{Top components and actual tests.}
Choose disjoint smooth dense opens in the two-dimensional components of the reduced fibre. The complement has dimension at most one. Compactly supported localization and the cohomological dimension bound identify \(H^4(F,\Lambda(2))\) with one copy of \(\Lambda\) for each such component, by their top traces. This is a permutation representation. Its \(G_C\)-orbits are the irreducible two-dimensional components over \(k(C)\); closing them in \(Y\) gives exactly the prime divisors \(E_i\) with image \(C\). Thus the invariant dual has dimension \(b\). This assertion counts geometric components after reduction; the multiplicities of their actual generic fibre cycles will enter the intersection tests.

For each \(j\), put
\begin{equation}
\label{eq:fibre-trace-display-14}
                       \delta_j=c_1(\mathcal O_Y(E_j))|_F.
\end{equation}
This is an invariant element of \(J_f(C)\): the divisor \(E_j\) has empty support over every surface generic point in \(\mathcal G_C\). Let \(\mu_i\in H_2(F)\) be the functional of the generic fibre of the actual intersection \(aE_i\). For an actual representative, take a common very ample multiple of \(a\), cut the finitely many \(E_i\) properly, and divide by that multiple. Each \(\mu_i\) is invariant. Pushing the intersections down to \(C\), and taking the coefficient of its generic point, gives
\begin{equation}
\label{eq:fibre-trace-display-15}
                \mu_i(\delta_j)
                  =\frac{\deg_Y(H_YaE_iE_j)}{\deg_C h}.
\end{equation}
The generic fibres in this equality are taken with their scheme-theoretic field-extension multiplicities. Since \(\deg_C h>0\), Lemma~\ref{lem:exceptional-matrix}, applied to \(f\) and \(t=1\), shows that this rational matrix is strictly negative definite and in particular invertible over \(\Lambda\). It follows that the \(b\) restrictions \(\mu_i|_{J_f(C)}\) are independent. The dimension just computed shows that they form a basis of \((J_f(C)^\vee)^{G_C}\).

The functional \(\lambda_{z,C}\) is invariant because its actual generic cycle is defined over \(k(C)\). For each \(j\), the same pushforward calculation yields
\begin{equation}
\label{eq:fibre-trace-display-16}
                   \lambda_{z,C}(\delta_j)
                      =\frac{\deg_Y(H_YzE_j)}{\deg_C h}=0.
\end{equation}
Surface summands of \(z\) over other curves can meet \(E_j\) only over finitely many points, and point-supported summands are also killed by \(H_Y\); thus only the generic contribution over \(C\) remains in this equality. Expand \(\lambda_{z,C}|_{J_f(C)}\) in the basis \(\mu_i|_{J_f(C)}\). Its zero evaluations on all \(\delta_j\), together with invertibility of the displayed matrix, force all coefficients to vanish. If \(b=0\), the invariant dual is zero and the same conclusion holds without any matrix. This proves the lemma.
\end{proof}

The lemma uses the auxiliary cohomology only to identify the dimension and the generic functoriality of the relevant local functionals. Their detecting matrix consists of actual rational intersection numbers. It does not identify numerical equivalence with homological equivalence on either fourfold.

\subsection{The supported trace functional}\label{sec:fibre2}

We make the support and degree conventions explicit. All complexes in this
subsection are constructible complexes of $\Lambda$-sheaves. For a closed
immersion $i_Z:Z\hookrightarrow M$, write
$R\underline\Gamma_Z K=i_{Z*}i_Z^!K$ for the complex of sheaves with support,
and $H_Z^q(M,\Lambda(t))$ for its hypercohomology. If
$q:M\to N$ is a proper morphism between smooth varieties of pure dimensions
$m,n$, respectively, Poincar\'e duality and the proper counit give the trace
\begin{equation}
\label{eq:fibre-trace-display-17}
 \operatorname{tr}_q:Rq_*\Lambda_M
       \longrightarrow\Lambda_N[2(n-m)](n-m).
\end{equation}
Thus the trace of a map between fourfolds has degree zero, while the trace
of a surface over a smooth curve has shift $[-2](-1)$. These traces are
compatible with composition and with the projection formula, also with
specified closed supports.

For an integral codimension-$c$ cycle $Z$ on a smooth variety $M$, its
supported fundamental class is
$\operatorname{cl}_{|Z|}(Z)\in H_{|Z|}^{2c}(M,\Lambda(c))$.
One may compute it as $e^{-1}u_*1$ using a proper smooth parametrization
$u:T\to Z\subset M$ of generic degree $e$. Here and below a field degree
includes its inseparable part. The equality follows on a dense smooth open
of $Z$ by trace. It extends uniquely across the remaining smaller support:
if $A\subset M$ has codimension at least $c+1$, then
\begin{equation}
\label{eq:fibre-trace-display-18}
 H_A^{2c}(M,\Lambda(c))=H_A^{2c+1}(M,\Lambda(c))=0.
\end{equation}
Indeed, by duality the corresponding compactly supported degrees on $A$
exceed $2\dim A$. The localization sequence now gives the stated
uniqueness. A Cartier divisor has its localized first Chern class, whose
generic coefficient is its actual order of vanishing. Pullback of such a
class agrees with the pulled-back Cartier divisor whenever that divisor
is defined. Products with ordinary divisor and Chern classes agree with
the corresponding supported cycle products. These conventions distinguish
an actual cycle from both its supported and its ordinary cohomology class.

\begin{lemma}[Supported trace of a surface over a curve]
\label{lem:supported-trace}
Let $q:M\to N$ be projective, with $M,N$ smooth quasi-projective varieties
of dimensions $m,n$, and let
$i:C\hookrightarrow N$ be a smooth closed curve. Let $z$ be an actual
rational surface cycle on $M$ supported on $q^{-1}C$. Put
$v=\operatorname{cl}_{q^{-1}C}(z)$, of degree $2m-4$ and twist $m-2$.
Cup product with $v$, followed by supported trace and purity, defines
\begin{equation}
\label{eq:fibre-trace-display-19}
\begin{split}
 \Phi_{q,z}:Rq_*\Lambda_M
 &\longrightarrow i_*i^!Rq_*\Lambda_M[2m-4](m-2)\\
 &\longrightarrow i_*i^!\Lambda_N[2n-4](n-2)
       \simeq i_*\Lambda_C[-2](-1).
\end{split}
\end{equation}
At a geometric generic point $\bar c$ of $C$, the map
$\mathcal H^2(\Phi_{q,z})_{\bar c}(1)$ is the functional
$[z_{\bar c}]:H^2(M_{\bar c},\Lambda(1))\to\Lambda$ of the actual
generic one-cycle. Its coefficients retain the Cartier and field-extension
multiplicities in that cycle.
\end{lemma}

\begin{proof}
Proper base change with support identifies
$Rq_*R\underline\Gamma_{q^{-1}C}\Lambda_M$ with
$i_*i^!Rq_*\Lambda_M$. Purity gives
$i^!\Lambda_N=\Lambda_C[-2(n-1)](-(n-1))$, so the displayed total
shift and twist are exactly $[-2](-1)$.

It remains to identify the resulting functional, rather than merely its
target. By linearity take an integral surface $Z$ and a proper smooth
parametrization $u:T\to Z\subset M$ of generic degree $e$. A projective
resolution of the surface permits $e=1$; allowing an alteration gives the
same calculation after division by $e$. Write $q u=i r$, where $r:T\to C$
is proper. The supported projection formula and transitivity of trace
give the following commutative diagram, in $D_c^b(N,\Lambda)$:
\begin{equation}
\label{eq:fibre-trace-display-20}
\begin{CD}
 Rq_*\Lambda_M @>{\Phi_{q,Z}}>> i_*\Lambda_C[-2](-1)\\
 @V{\mathrm{res}_u}VV @|\\
 i_*Rr_*\Lambda_T @>{e^{-1}i_*\operatorname{tr}_r}>>
                         i_*\Lambda_C[-2](-1).
\end{CD}
\end{equation}
Here $\mathrm{res}_u$ is induced by $\Lambda_M\to Ru_*\Lambda_T$.
To check the square, express $v=e^{-1}u_*1$ with its indicated support and
use $(u_*1)\cup\alpha=u_*(u^*\alpha)$. The trace of $u$ has shift
$[2m-4](m-2)$; composing it with the trace of $q$ and then applying purity
along $C$ leaves precisely the trace of $r$ in the bottom row.

At $\bar c$ the bottom row is restriction to the generic curve of $T$
followed by its degree-two trace. If $r$ is dominant, the geometric
irreducible components of its generic fibre form one Galois orbit, and
their top cohomology is the corresponding permutation module. The trace
functional is therefore determined up to a scalar by invariance. Pairing
it with the first Chern class of a relatively ample line bundle fixes that
scalar as the degree on the actual generic fibre, with all generic
multiplicities. The proper cycle identity $u_*[T]=e[Z]$ and the divisor
projection formula show that division by $e$ gives exactly
$[Z_{\bar c}]$. A surface mapping to a point of $C$ has zero generic
functional on both sides. This proves the assertion for every summand of
$z$.
\end{proof}

For our original $f:Y\to X$, restrict to an open of $X$ on which the
chosen marked curve $C$ is smooth and closed and is disjoint from the other
marked supports; use the same notation for these restrictions. The ambient
dimensions are still four. Lemma~\ref{lem:supported-trace} specializes to
the required morphism
\begin{equation}
\begin{split}
 Rf_*\Lambda_Y
 &\xrightarrow{\ \cup v\ } i_*i^!Rf_*\Lambda_Y[4](2)\\
 &\xrightarrow{\ i_*i^!\operatorname{tr}_f[4](2)\ }
       i_*i^!\Lambda_X[4](2)
       \simeq i_*\Lambda_C[-2](-1),
 \qquad v=\operatorname{cl}_{f^{-1}C}(z).
\end{split}\label{eq:B2}
\end{equation}
Taking $\mathcal H^2$ at $\bar c$ and twisting by one is thus the actual
curve functional used in Section~\ref{sec:fibre1}. No assumption on the
dimension or smoothness of the whole fibre of $f$ was used to define the
trace. The same lemma, with $(m,n)=(3,2)$, will identify the vertical
divisor functionals in Section~\ref{sec:fibre4}.

\subsection{Pulling back supported cycles}\label{sec:fibre3}

\begin{lemma}[Actual supported pullback and trace compatibility]
\label{lem:supported-pullback}
Let $\pi:W\to Y$ be a proper dominant generically finite morphism of
smooth projective integral fourfolds, let $g=f\pi$, and put
$d=[k(W):k(Y)]$. For the fixed actual rational surface cycle $z$ of
Section~\ref{sec:birred}, there is an actual rational surface cycle $z_W$
on $W$, supported over the same marked curves and points of $X$, such that
\begin{equation}
\label{eq:fibre-trace-display-22}
 \operatorname{cl}_{\pi^{-1}|z|}(z_W)
       =\pi^*\operatorname{cl}_{|z|}(z)
       \quad\hbox{in }H^4_{\pi^{-1}|z|}(W,\Lambda(2)).
\end{equation}
For every marked curve $C$ its generic cycle functional satisfies
\begin{equation}
\begin{gathered}
 [z_{W,\bar c}]=[z_{\bar c}]\circ
       \mathcal H^2(Rf_*\operatorname{tr}_\pi)_{\bar c}(1),\\
       \text{as functionals on }H^2(W_{\bar c},\Lambda(1)).
\end{gathered}
       \label{eq:B3}
\end{equation}
The ordinary class of $z_W$ is $\pi^*\operatorname{cl}(z)$, its numerical
class is $\pi^*z$, and $\deg_W(z_W^2)=d\deg_Y(z^2)$.
\end{lemma}

\begin{proof}
We first construct the supported representative; its ordinary class alone
would not suffice for \eqref{eq:B3}. Treat each integral surface $S$ in $z$
separately. Choose a projective smooth surface $T$ with a proper
parametrization $u:T\to S\subset Y$ of generic degree $e_S$, taking a
surface resolution if desired. Put $M=T\times Y$, and let $R\subset M$
be the graph of $u$. The graph is a smooth closed subscheme of codimension
four, with normal bundle $N=u^*T_Y$ on $R\simeq T$.

Let $b:\widetilde M=\operatorname{Bl}_R M\to M$, with exceptional divisor
$j:D\hookrightarrow\widetilde M$. In the convention of lines,
$D=\mathbf P_R(N)$, with projection $p:D\to R$ and
$\xi=c_1(\mathcal O_D(1))=-D|_D$. Purity identifies
$H_D^8(\widetilde M,\Lambda(4))$ with $H^6(D,\Lambda(3))$. Under this
identification the pullback of the supported graph class is
\begin{equation}\label{eq:graph-excess-polynomial}
 b^*\operatorname{cl}_R(R)\ \longleftrightarrow\
 \alpha=\sum_{j=0}^{3}p^*c_{3-j}(N)\xi^j.
\end{equation}
Here is a direct verification. Trace back to $R$ gives $p_*\alpha=1$.
Restriction to $D$ after forgetting supports gives
\begin{equation}
\label{eq:fibre-trace-display-25}
 -\xi\alpha=p^*c_4(N),\qquad
 \xi^4+p^*c_1(N)\xi^3+p^*c_2(N)\xi^2
              +p^*c_3(N)\xi+p^*c_4(N)=0.
\end{equation}
The first equality is the divisor self-intersection formula compared with
the self-intersection of the smooth graph; the second is the projective
bundle relation in the lines convention. The projective bundle basis
$1,\xi,\xi^2,\xi^3$ makes these conditions determine $\alpha$ and gives
\eqref{eq:graph-excess-polynomial}. In this situation $c_4(N)=0$ because
$T$ is a surface. Every coefficient and factor extends to $\widetilde M$:
with $q_T:\widetilde M\to T$, set
\begin{equation}
\label{eq:fibre-trace-display-26}
 \widetilde\alpha=
       \sum_{j=0}^{3}q_T^*c_{3-j}(N)(-D)^j
       \quad\hbox{in }\mathrm{CH}^3(\widetilde M)_{\mathbb Q}.
\end{equation}
Consequently $b^*\operatorname{cl}_R(R)$ is the supported class of the
Cartier product $D\cdot\widetilde\alpha$.

Set $M'=T\times W$ and $q=1_T\times\pi:M'\to M$. Blow up the
inverse-image ideal of $R$ on $M'$ and take a projective smooth integral
alteration of that blowup, using \cite[Theorem 4.1]{deJong96}. There is a
commutative square
\begin{equation}
\label{eq:fibre-trace-display-27}
\begin{CD}
 \widehat M @>{\widetilde q}>> \widetilde M\\
 @V{a}VV @VV{b}V\\
 M' @>{q}>> M,
\end{CD}
\end{equation}
where $a$ is proper generically finite of degree
$e=[k(\widehat M):k(M')]>0$. Both $M'$ and $\widehat M$ are smooth of
dimension six. The square is only asserted to commute; it need not be
Cartesian. The dominant map $\widetilde q$ pulls $D$ back to an effective
Cartier divisor $D'$, with support $a^{-1}q^{-1}(R)$. The ordinary Chern
classes in $\widetilde\alpha$ pull back as Chern classes of the specified
bundles, so the product
\begin{equation}
\label{eq:fibre-trace-display-28}
 \gamma=D'\cdot\widetilde q^*\widetilde\alpha
                 \quad\hbox{in }\mathrm{CH}_2(|D'|)_{\mathbb Q}
\end{equation}
has an actual rational cycle representative on that support. Its
supported cohomology class is $a^*q^*\operatorname{cl}_R(R)$. The supported
trace projection formula now gives
\begin{equation}
\label{eq:fibre-trace-display-29}
 \operatorname{cl}_{q^{-1}R}\bigl(e^{-1}a_*\gamma\bigr)
       =q^*\operatorname{cl}_R(R)
       \quad\hbox{in }H^8_{q^{-1}R}(M',\Lambda(4)),
\end{equation}
because the proper degree identity is $a_*a^*=e$ on these pulled-back
classes. The integer $e$ includes the inseparable degree; division takes
place in $\mathbb Q$ and $\Lambda$, not in the ground field.

Projection to $W$ is proper because $T$ is projective. Choose an actual
cycle representing
\begin{equation}
\label{eq:fibre-trace-display-30}
 z_{W,S}=\frac{1}{e_Se}(\operatorname{pr}_W)_*a_*\gamma
                 \quad\hbox{in }\mathrm{CH}_2(\pi^{-1}S)_{\mathbb Q}.
\end{equation}
Integration along the smooth projective factor $T$ commutes with arbitrary
base change, including the indicated supports. More explicitly the
following square commutes, by the trace base-change identity for the
product projection and the localization sequence for the support and its
open complement:
\begin{equation}
\label{eq:fibre-trace-display-31}
\begin{CD}
 H_R^8(T\times Y,\Lambda(4)) @>{q^*}>>
                    H_{q^{-1}R}^8(T\times W,\Lambda(4))\\
 @V{(\operatorname{pr}_Y)_*}VV
                    @VV{(\operatorname{pr}_W)_*}V\\
 H_S^4(Y,\Lambda(2)) @>{\pi^*}>>
                    H_{\pi^{-1}S}^4(W,\Lambda(2)).
\end{CD}
\end{equation}
Since $(\operatorname{pr}_Y)_*[R]=e_S[S]$ as actual cycles, this proves
the required supported class identity for $S$. Extend linearly to $z$.
All chosen representatives remain on their stated supports. This explicit
construction is also compatible with the refined Gysin cycle-class
comparison of \cite[Theorem 1.2, a special case of Theorem 2.34]{Olsson};
no transversality of $\pi^{-1}S$ is required.

We next prove the trace identity. On the open used in \eqref{eq:B2} for $C$, use
$i:C\hookrightarrow X$, and abbreviate
$\mathcal K_W=Rg_*\Lambda_W$, $\mathcal K_Y=Rf_*\Lambda_Y$ and
$t=Rf_*\operatorname{tr}_\pi$. For
$v_C=\operatorname{cl}_{f^{-1}C}(z)$, the projection formula with support
is the commutative square
\begin{equation}
\label{eq:fibre-trace-display-32}
\begin{CD}
 \mathcal K_W @>{\cup\,\pi^*v_C}>> i_*i^!\mathcal K_W[4](2)\\
 @V{t}VV @VV{i_*i^!t[4](2)}V\\
 \mathcal K_Y @>{\cup\,v_C}>> i_*i^!\mathcal K_Y[4](2).
\end{CD}
\end{equation}
The supported class just constructed is essential in the top row.
Composing the right column with $i_*i^!\operatorname{tr}_f[4](2)$,
using $\operatorname{tr}_g=\operatorname{tr}_f\circ t$, and then applying
purity gives
\begin{equation}
\label{eq:fibre-trace-display-33}
\begin{CD}
 \mathcal K_W @>{\Phi_{g,z_W}}>> i_*\Lambda_C[-2](-1)\\
 @V{t}VV @|\\
 \mathcal K_Y @>{\Phi_{f,z}}>> i_*\Lambda_C[-2](-1).
\end{CD}
\end{equation}
Lemma~\ref{lem:supported-trace}, followed by
$\mathcal H^2(-)_{\bar c}(1)$, proves \eqref{eq:B3}.

Forgetting supports gives the ordinary class equality. A homologically
zero difference has zero intersections with every complementary algebraic
cycle, so the numerical class is $\pi^*z$. Finally the ordinary projection
formula and the degree identity for $\pi$ give
$\deg_W(z_W^2)=d\deg_Y(z^2)$. This conclusion asserts numerical equality,
not a Chow equality for an arbitrary choice of the representative $z_W$.
\end{proof}

The morphism $\mathcal H^2(Rf_*\operatorname{tr}_\pi)(1)$ commutes with
every geometric generization. Thus \eqref{eq:B3} and the detection statement of
Section~\ref{sec:fibre1} show that $[z_{W,\bar c}]$ annihilates the common
kernel of the generizations to all the generic surfaces specified there.
This assertion concerns the full altered fibre, including any new
components created by $\pi$.

\subsection{Algebraic representatives of generization functionals}
\label{sec:fibre4}

Assume that the reduced inverse image of $|E|$ on $W$ is SNC, with smooth
integral components $Y_i$. For each component mapping onto a surface $S$,
write its Stein factorization as
\begin{equation}
\label{eq:fibre-trace-display-34}
 Y_i\xrightarrow{p_i}S_i\xrightarrow{\sigma_i}S.
\end{equation}
The surface $S_i$ is normal and integral, $\sigma_i$ is finite, and the generic
fibre of $p_i$ has dimension one. Fix a marked curve $C\subset S$.
For every integral curve $B\subset S_i$ above $C$, let $D_{iB}$ be the
closure on $Y_i$ of the divisorial cycle obtained by pulling back $B$
near its generic point. This is an actual divisor with its orders of
vanishing, rather than a chosen numerical class. Since $Y_i$ is smooth,
it is a Cartier divisor on $Y_i$.

\begin{lemma}[Stein vertical trace specialization]
\label{lem:stein-vertical-trace}
With this notation, every functional obtained by generizing from
$\bar c$ to a geometric generic point of $S$ and then taking the top trace
of one geometric curve component of the fibre is a nonzero scalar
multiple of a functional of one geometric branch of $D_{iB}$, for some
$i,B$. The branch is taken over a geometric point of $B$ above $\bar c$.
It retains the Cartier multiplicities of $D_{iB}$ and the multiplicities
of its geometric generic fibre over $B$.
\end{lemma}

\begin{proof}
First consider $p=p_i:V=Y_i\to S_i$. Normality and Stein factorization
identify $k(S_i)$ with the algebraic closure of $k(S_i)$ inside $k(V)$.
After a separable closure of $k(S_i)$ the generic fibre is therefore
irreducible; the remaining purely inseparable base change does not change
topological irreducibility. Thus the geometric generic fibre is
irreducible after reduction. This assertion does not assert geometric
reducedness. If $\mu_\eta$ is its generic multiplicity, its degree-two
trace is $\mu_\eta$ times the top trace of the reduced component, as is
seen by pairing with an ample divisor.

Let $b$ be the generic point of $B$. The local ring
$\mathcal O_{S_i,b}$ is a DVR because $S_i$ is a normal surface. Its
nonzero elements remain nonzero in the local domains of the dominant
integral source $V$. Those domains are torsion-free, hence flat, over this
DVR. A local parameter for $B$ consequently pulls back to a Cartier
divisor. Its coefficients are the lengths at the generic points of the
fibre, so they are exactly the scheme-theoretic multiplicities required
in $D_{iB}$.

Choose a smooth open $S_i^\circ\subset S_i$ containing $b$ on which
$B^\circ=B\cap S_i^\circ$ is smooth and closed. The complement may be
taken finite. We may also remove the finite locus of fibres of $p_i$
of dimension at least two: a curve of such fibres would give a
three-dimensional proper closed subset of the integral threefold $Y_i$.
Over this open the full Cartier pullback of $B^\circ$ has no component
mapping to a point of $B^\circ$, and is the restriction of $D_{iB}$.
Put $V^\circ=p^{-1}S_i^\circ$ and let
$\iota:B^\circ\hookrightarrow S_i^\circ$ be the inclusion.

The trace between the smooth threefold and smooth surface is
\begin{equation}
\label{eq:fibre-trace-display-35}
 \operatorname{tr}_p:Rp_*\Lambda_{V^\circ}
       \longrightarrow\Lambda_{S_i^\circ}[-2](-1).
\end{equation}
Write $\tau_p=\mathcal H^2(\operatorname{tr}_p)(1):
R^2p_*\Lambda(1)\to\Lambda$. Let
$\kappa_B=\operatorname{cl}_{B^\circ}(B^\circ)
 \in H^2_{B^\circ}(S_i^\circ,\Lambda(1))$.
Its pullback is the supported class of $D_{iB}|_{V^\circ}$.
The projection formula with support gives the commutative diagram
\begin{equation}
\label{eq:fibre-trace-display-36}
\begin{CD}
 Rp_*\Lambda_{V^\circ} @>{\cup\,p^*\kappa_B}>>
              \iota_*\iota^!Rp_*\Lambda_{V^\circ}[2](1)\\
 @V{\operatorname{tr}_p}VV
              @VV{\iota_*\iota^!\operatorname{tr}_p[2](1)}V\\
 \Lambda_{S_i^\circ}[-2](-1) @>{\kappa_B[-2](-1)}>>
              \iota_*\iota^!\Lambda_{S_i^\circ}.
\end{CD}
\end{equation}
Purity identifies the lower right corner with
$\iota_*\Lambda_{B^\circ}[-2](-1)$, and the lower arrow with ordinary
restriction under that identification. The upper arrow followed by the
right arrow is exactly the supported surface trace of
Lemma~\ref{lem:supported-trace}, with $(m,n)=(3,2)$. Decomposing the
Cartier divisor as its actual surface cycle therefore shows
\begin{equation}
\label{eq:fibre-trace-display-37}
 (\tau_p)_{\bar b}
     =[(D_{iB})_{\bar b}]
       \quad\hbox{on }H^2(V_{\bar b},\Lambda(1)).
\end{equation}
In particular this equality counts both the local Cartier orders and any
multiplicities produced by the geometric field extension. Naturality of
the sheaf map $\tau_p$ makes the following stalk square commute for each
chosen generization:
\begin{equation}
\label{eq:fibre-trace-display-38}
\begin{CD}
 H^2(V_{\bar b},\Lambda(1)) @>{\mathrm{gen}}>>
                    H^2(V_{\bar\eta},\Lambda(1))\\
 @V{[(D_{iB})_{\bar b}]}VV @VV{\mu_\eta\,\mathrm{tr}_{\mathrm{red}}}V\\
 \Lambda @= \Lambda .
\end{CD}
\end{equation}
It proves the asserted scalar relation for this branch.

It remains to account for all branches in the original map to $S$.
Every geometric curve component over its generic point belongs to some
$Y_i$ dominating $S$: the inverse image is supported on the indicated
divisors, and an intersection of two such divisors has dimension two, so
cannot contain a curve over the generic point of $S$. Passing to the
strict henselization of $S$ at $\bar c$, the finite algebra defining
$S_i\to S$ splits into local factors indexed by its geometric closed
points. A chosen generization therefore lifts to one of those factors
and to a branch of a curve $B$ over $C$. On the connected Stein part the
generic reduced curve has a single top trace. The preceding stalk square
expresses its generization functional by the actual vertical branch.
Although there can be many choices of generization, their trace
functionals are obtained from these finitely many branches.
\end{proof}

The next elementary fact specifies exactly where finite averaging is
used.

\begin{lemma}[Averaging a finite source]\label{lem:finite-source-average}
Let a group $G$ act on a finite set $\Omega$, let
$P=\Lambda[\Omega]$, and let $\psi:P\to V$ be a $G$-equivariant linear map
to a $\Lambda$-representation $V$. No finiteness assumption is imposed on
the action on $V$. If $w\in\psi(P)$ is $G$-invariant, then $w$ is a
$\Lambda$-linear combination of
$\psi(\sum_{\omega\in O}\omega)$, where $O$ runs through the $G$-orbits
in $\Omega$.
\end{lemma}

\begin{proof}
The action on $P$ factors through a finite group $\Gamma$, and so does
its action on $\psi(P)$. For an arbitrary $u\in P$ with $\psi(u)=w$,
the vector $|\Gamma|^{-1}\sum_{\gamma\in\Gamma}\gamma u$ still maps to
$w$ and is constant on each orbit. Division by $|\Gamma|$ is valid
because $\Lambda$ has characteristic zero.
\end{proof}

\begin{proposition}[Actual vertical generators of the required functional]
\label{prop:vertical-generators}
For the cycle $z_W$ of Lemma~\ref{lem:supported-pullback} and each marked
curve $C$,
\begin{equation}
\label{eq:fibre-trace-display-39}
 [z_{W,\bar c}]\ \in\
 \sum_{i,B}\Lambda\,[(j_{i*}D_{iB})_{\bar c}]
           \ \subset H_2(W_{\bar c}),
\end{equation}
where $j_i:Y_i\hookrightarrow W$, the sum is finite, and $i,B$ range
over the surface components and curves above $C$ just described.
\end{proposition}

\begin{proof}
By \eqref{eq:B3} and Section~\ref{sec:fibre1}, the functional on the left
annihilates the common kernel of all the specified generizations. In a
finite-dimensional vector space the annihilator of a common kernel is
the span of the images of the dual maps; finitely many of these images
already span it, even if the original family of maps is infinite.
The fibre over a generic surface has dimension at most one, so its
degree-two dual is generated by the top traces of its geometric curve
components. Lemma~\ref{lem:stein-vertical-trace} expresses their
generizations by the finitely many vertical branch functionals.

Take the finite set of those branches, enlarging it by its finite
$G_C$-orbits, and map its permutation module to $H_2(W_{\bar c})$.
The cycle $z_W$ is defined over $k$, so its generic functional is
$G_C$-invariant. Lemma~\ref{lem:finite-source-average} gives an
expression using orbit sums. These sums are realized by actual
divisors, not merely invariant vectors: for a fixed $B\to C$, put
$\epsilon_B=[k(B):k(C)]_{\mathrm{insep}}$. For a geometric point
$\bar b$ of $B$ above $\bar c$, let
$\iota_{i,\bar b}:(Y_i)_{\bar b}\to W_{\bar c}$ be the natural proper
map. The generic base change
of this finite extension has one point for each separable embedding,
each of length $\epsilon_B$. Therefore, as cycle functionals,
\begin{equation}
\label{eq:fibre-trace-display-40}
 [(j_{i*}D_{iB})_{\bar c}]
       =\epsilon_B\sum_{\bar b\ {\rm above}\ \bar c}
               (\iota_{i,\bar b})_*[(D_{iB})_{\bar b}],
\end{equation}
where pushforward of a functional is dual to cohomological pullback.
The internal Cartier and generic-fibre multiplicities
have already been included in each summand. The positive integer
$\epsilon_B$ is invertible in $\Lambda$. Thus every orbit sum in this
expression is a nonzero rational multiple of the generic functional
of an actual $D_{iB}$, proving the proposition.
\end{proof}

The proposition supplies coefficients in $\Lambda$ on a fixed finite
list of actual divisors. It does not assert that an arbitrary
$\ell$-adic class is algebraic, or that the action on all of
$H^2(W_{\bar c},\Lambda(1))$ has finite monodromy. Section~\ref{sec:presentation}
will descend only the finite rational intersection equations needed for
the sign calculation.

\section{Simultaneous presentations with vertical vanishing}
\label{sec:presentation}

\subsection{A common normal-crossings alteration}
\label{sec:presentation1}

Keep $f:Y\to X$, $E=\sum n_iE_i$, $H_Y=f^*h$, $a$ and $z$ as in
Section~\ref{sec:birred}, with the fixed actual representative of $z$
supported over finitely many curves and points. For each marked curve
$C$, blow up the image of its inverse-image ideal on the current
modification of $Y$. Successive such blowups make every marked ideal
invertible; invertibility survives the subsequent dominant pullbacks.
Their centres are supported on $|E|$. Take a projective smooth integral
alteration of this modification for which the reduced inverse image of
$|E|$ is a strict normal-crossings divisor, using
\cite[Theorem 4.1]{deJong96}. Write
\begin{equation}
\label{eq:simultaneous-presentation-display-01}
\begin{gathered}
 \pi:W\to Y,\qquad g=f\pi,\qquad d=[k(W):k(Y)],\\
 \pi^*E=\sum_{i=1}^nF_i,\qquad F_i=m_iY_i,\qquad B=-\pi^*E,\\
 H=g^*h,\qquad P=\pi^*a .
\end{gathered}
\end{equation}
The $Y_i$ are smooth integral threefolds and $m_i>0$. Both $H$ and $P$
are nef. Fix an ample rational divisor $A$ on $W$. For sufficiently large
positive rational $t$,
\begin{equation}
\label{eq:simultaneous-presentation-display-02}
 B^+=B+tH=\pi^*(-E+tH_Y)
\end{equation}
is the pullback of an ample divisor on $Y$, because $-E$ is relatively
ample. On a component or double surface mapping to a point of $X$, $H$
is numerically zero and $B^+$ has the same numerical restriction as $B$.
Every marked inverse image $g^{-1}(C)$ is supported on a union of the
$Y_i$, because its ideal is invertible.

Choose the actual rational cycle $v=z_W$ supplied by
Lemma~\ref{lem:supported-pullback}. Its numerical class is $\pi^*z$.
For $j_i:Y_i\hookrightarrow W$, the notation $F_id_i$ means
$m_i j_{i*}d_i$. We shall construct rational Cartier divisors $d_i$ with
\begin{equation}
\label{eq:simultaneous-presentation-display-03}
 v=\sum_i m_i j_{i*}d_i
\end{equation}
as an equality of actual rational surface cycles on $W$, and with
\begin{equation}
\begin{array}{ll}
 H^2d_i=Hd_i^2=HBd_i=0 & \text{on every }Y_i,\\
 HAd_i=HPd_i=0 & \text{on components mapping to a curve},\\
 H(\partial d)_e=0 & \text{on every double surface}.
\end{array}\label{eq:B4}
\end{equation}
Each entry of \eqref{eq:B4} is an intersection degree on the specified stratum.
It is not an assertion that $d_i$ is numerically zero on the threefold.
The double surfaces $S_e$, their orientations and the differences
$(\partial d)_e$ retain the conventions of Section~\ref{sec:snc}.

\subsection{Allocation of actual cycle components}
\label{sec:presentation2}

We separate the two descent steps used in the construction.

\begin{lemma}[Degree-two exactness for the closed cover]
\label{lem:closed-cover-degree-two}
Let $T$ be proper over a separably closed field, and let $T=\bigcup_jT_j$
be a finite closed cover. Suppose that pairwise intersections have
dimension at most one, triple intersections have dimension at most zero,
and fourfold intersections are empty. Then the sequence
\begin{equation}
\label{eq:simultaneous-presentation-display-05}
 \bigoplus_{j<k}H_2(T_j\cap T_k)
       \longrightarrow\bigoplus_jH_2(T_j)
       \longrightarrow H_2(T)
\end{equation}
is exact at the middle term. The first map is the alternating proper
pushforward, and $H_2(U)=H^2(U,\Lambda(1))^\vee$.
\end{lemma}

\begin{proof}
Put
$T^{[a]}=\coprod_{j_0<\cdots<j_a}T_{j_0}\cap\cdots\cap T_{j_a}$.
The augmented alternating complex of constant sheaves pushed from these
closed subspaces is exact: at each geometric point it is the augmented
cochain complex of the simplex on the covering members containing that
point. Its cohomology spectral sequence has
\begin{equation}
\label{eq:simultaneous-presentation-display-06}
 E_1^{a,b}=H^b(T^{[a]},\Lambda(1))
       \ \Longrightarrow\ H^{a+b}(T,\Lambda(1)),\qquad a,b\ge0.
\end{equation}
The relevant part of its $E_1$ page is
\begin{table}[H]
\centering
\caption{Potentially nonzero terms on the first Cech spectral-sequence page (from the indicated strata).}
\label{tab:cech-page}
\(\begin{array}{c|cccc}
 b\backslash a&0&1&2&a\ge3\\ \hline
 2&H^2(T^{[0]})&H^2(T^{[1]})&0&0\\
 1&H^1(T^{[0]})&H^1(T^{[1]})&0&0\\
 0&H^0(T^{[0]})&H^0(T^{[1]})&H^0(T^{[2]})&0 .
\end{array}\)
\end{table}
Coefficients $\Lambda(1)$ are suppressed only in this table. In
particular the displayed $H^1$ groups need not vanish.
There is no incoming differential at $(0,2)$. After taking the first
differential, the only possible further outgoing differentials are
\begin{equation}
\label{eq:simultaneous-presentation-display-08}
 d_2:E_2^{0,2}\to E_2^{2,1},\qquad
 d_3:E_3^{0,2}\to E_3^{3,0}.
\end{equation}
The first target is zero because the triple intersections are
zero-dimensional; the second is zero because the fourfold intersections
are empty. Later targets have negative second index. Hence
$E_\infty^{0,2}=E_2^{0,2}$, and the image of
$H^2(T)\to H^2(T^{[0]})$ is exactly the kernel of the first difference
map to $H^2(T^{[1]})$. All these vector spaces are finite-dimensional.
Dualizing gives the assertion.
\end{proof}

\begin{lemma}[Descent of a finite intersection system]
\label{lem:rational-intersection-descent}
On finitely many smooth projective threefolds $Y_j$, fix rational
divisor classes $H_j$ and actual rational divisors
\begin{equation}
\label{eq:simultaneous-presentation-display-09}
 D_j(u)=D_{j,0}+\sum_{\alpha=1}^N u_\alpha D_{j,\alpha}.
\end{equation}
For each $j$ fix a finite rational test set $\mathcal T_j$ containing
$D_{j,0},D_{j,1},\ldots,D_{j,N}$. If the affine equations
\begin{equation}
\label{eq:simultaneous-presentation-display-10}
 \deg_{Y_j}(H_jD_j(u)T)=0\qquad(j,\ T\in\mathcal T_j)
\end{equation}
have a solution over $\Lambda$, they have a solution $u_0\in\mathbb Q^N$.
At that solution $\deg_{Y_j}(H_jD_j(u_0)^2)=0$ for every $j$.
\end{lemma}

\begin{proof}
Every displayed equation is affine linear in $u$, with rational
coefficients; the divisor $T$ in it is fixed. Row reduction, or equality
of the ranks of the coefficient and augmented matrices, is unchanged
by the extension $\mathbb Q\subset\Lambda$. This gives $u_0$ over
$\mathbb Q$. The additional square equality is the linear combination
\begin{equation}
\label{eq:simultaneous-presentation-display-11}
 \deg H_jD_j(u_0)^2
   =\deg H_jD_j(u_0)D_{j,0}
       +\sum_\alpha (u_0)_\alpha
                    \deg H_jD_j(u_0)D_{j,\alpha}=0.
\end{equation}
Thus no quadratic equation is descended from $\Lambda$.
\end{proof}

Fix a marked curve $C$. Initially assign every surface summand of $v$
dominating $C$ to one component $Y_j$ mapping onto $C$. Such a component
exists because $g^{-1}(C)$ is divisorial, while a component with a proper
closed image in $C$ cannot contain that surface. At this stage use
unweighted pushforwards, and divide by $m_i$ only at the end.

There are two kinds of actual cycle variables. First, for each divisor
$D_{iB'}$ of Section~\ref{sec:fibre4}, on a component over a surface
containing $C$, choose for each of its prime summands a component over
$C$ that contains the same surface. Add $D_{iB'}$ on $Y_i$ and subtract
that identical weighted surface cycle on the chosen components over
$C$. This gives a finite list of rational divisor tuples whose
pushforward sums are zero as actual cycles. Proposition~\ref{prop:vertical-generators}
permits coefficients in $\Lambda$ for which the remaining sum of generic
curve functionals on the components over $C$ is zero in
$H_2(W_{\bar c})$.

For the second kind of variable, take double surfaces between components
over $C$. To justify that they suffice, let
$T_j=(Y_j\times_C\bar c)_{\mathrm{red}}$ for all such components. Use
the entire reduced fibre $T_j$, including every geometric branch.
These closed subspaces cover $(W_{\bar c})_{\mathrm{red}}$, by
principalization of the ideal of $C$. Their pairwise intersections are
curves or smaller subspaces. SNC triple intersections on $W$ have
dimension one, hence their generic fibres over $C$ have dimension at
most zero; fourfold intersections cannot dominate $C$.
Lemma~\ref{lem:closed-cover-degree-two} therefore gives
\begin{equation}
 \bigoplus_{j<k}H_2(T_j\cap T_k)
       \longrightarrow\bigoplus_jH_2(T_j)
       \longrightarrow H_2(W_{\bar c}),
       \label{eq:B5}
\end{equation}
exact at the middle term. Passing to reductions does not change these
\'etale cohomology groups.

The residual tuple of generic functionals is $G_C$-invariant and lies
in the kernel of the last map. The first group in \eqref{eq:B5} is generated by
top traces of its proper curve components. Each is a geometric generic
component of an actual double surface $S_e$ dominating $C$. Its span is
a finite permutation source. Lemma~\ref{lem:finite-source-average}
therefore supplies a preimage constant on its finite orbits.
An orbit sum is a nonzero rational multiple of the actual generic cycle
of the corresponding integral $S_e$, including its inseparable
multiplicity. Add opposite copies of that same actual surface on the
two components. This makes every separate generic curve functional
zero, initially with coefficients in $\Lambda$. Every transfer has
pushforward zero before taking Chow, numerical or cohomology classes.

Collect the variables of both kinds in a finite list $u$. On each
component $Y_j$ over $C$ the resulting divisor has the form
$D_j(u)=D_{j,0}+\sum_\alpha u_\alpha D_{j,\alpha}$ with actual rational
coefficient divisors. Use the complete fixed test set
\begin{equation}
\label{eq:simultaneous-presentation-display-13}
\begin{split}
 \mathcal T_j=
 \{D_{j,0},D_{j,1},\ldots,D_{j,N}\}
 &\ \cup\ \{[S_e]_j:e\text{ is incident to }j\}\\
 &\ \cup\ \{A|_{Y_j},P|_{Y_j},B|_{Y_j},H|_{Y_j}\}.
\end{split}
\end{equation}
The equation with $H|_{Y_j}$ is automatic on a component over a curve,
but may harmlessly be included. Impose
\begin{equation}
 \deg_{Y_j}\bigl(H D_j(u)T\bigr)=0
              \qquad(T\in\mathcal T_j).
              \label{eq:B6}
\end{equation}
The preliminary $\Lambda$-solution satisfies every equation: projection
to $C$ identifies this degree with
\begin{equation}
\label{eq:simultaneous-presentation-display-15}
 (\deg_C h)\,
   [D_j(u)_{\bar c}]
       \bigl(c_1(T)|_{T_j}\bigr),
\end{equation}
with all multiplicities retained in the generic cycle. The separate
generic functional is zero by construction.
Lemma~\ref{lem:rational-intersection-descent} now gives rational
coefficients satisfying \eqref{eq:B6}, including $HD_j(u)^2=0$.

Only these intersection equalities, not the entire preliminary
$\ell$-adic vanishing, are retained after rational descent.
Apply the construction to each marked curve. Other curve components
receive at most surfaces over points. Assign the remaining point-image
surface summands of $v$ to any containing $Y_i$; they are divisors there
because $Y_i$ is smooth. Every product involving $H$ and such a surface
has degree zero, including cross terms in the divisor square. Finally
divide the unweighted divisor on $Y_i$ by $m_i$ to obtain $d_i$.
The actual identity $v=\sum_iF_id_i$ is preserved. All vertex equations
of \eqref{eq:B4} on curve and point components now hold, since $H^2$ is
numerically zero on a component over a curve.

\subsection{Horizontal degree calculation}
\label{sec:presentation3}

On a component $Y_i$ mapping to a surface $S$, the construction gives,
off finitely many points of its normal Stein surface $S_i$, the pullback
of a rational divisor cycle $D_i$ on $S_i$. Extra summands map to points.
On the regular open $U_i\subset S_i$ with finite complement, $D_i$ is
Cartier and $d_i=p_i^*D_i$. Write $h_i$ for the pullback of $h|_S$ to
$S_i$.

We record why these descriptions suffice for the degree calculations.
On $U_i$, the divisor projection formula gives
\begin{equation}
\label{eq:simultaneous-presentation-display-16}
 (p_i)_*(d_i\cap[Y_i])=0,\qquad
 (p_i)_*(d_i^2\cap[Y_i])=0,
\end{equation}
in dimensions two and one, respectively, since
$(p_i)_*[Y_i]=0$ in dimension three. These equalities extend across the
finite complement: its Chow groups in dimensions two and one are
zero, and localization makes restriction in these dimensions
injective. Point-image summands likewise push to zero in the required
dimensions. Pairing with $h_i^2$ and $h_i$ gives
$H^2d_i=Hd_i^2=0$. If a double surface $S_e$ maps to a curve or point,
$(p_i)_*[S_e]=0$ in dimension two; the same argument gives
$Hd_i[S_e]_i=0$. Together with the incident-surface tests in \eqref{eq:B6}, this
proves $H(\partial d)_e=0$ for every edge with image dimension at most
one. This argument does not require a smooth pullback hyperplane.

Put
\begin{equation}
\label{eq:simultaneous-presentation-display-17}
 e_i=[k(S_i):k(S)],\qquad
 b_i=\frac{\deg_{S_i}(h_iD_i)}{e_i}.
\end{equation}
If $S_e\subset Y_i$ dominates $S$, its map to $S_i$ is generically
finite. The same projection formula, first on $U_i$ and then by
localization, gives
\begin{equation}
\label{eq:simultaneous-presentation-display-18}
 Hd_i[S_e]_i=[k(S_e):k(S_i)]\,\deg_{S_i}(h_iD_i)
           =[k(S_e):k(S)]\,b_i.
\end{equation}
Likewise
\begin{equation}
\label{eq:simultaneous-presentation-display-19}
 HBd_i=\gamma_i b_i,\qquad
 \gamma_i=e_i\,\deg\bigl(B|_{(Y_i)_{\eta_i}}\bigr)\ge0,
\end{equation}
where $\eta_i$ is the generic point of $S_i$ and the degree uses the
actual generic curve fibre. Indeed $(p_i)_*(B\cap[Y_i])$ is that degree
times $[S_i]$. It is nonnegative because $B$ and the nef divisor $B^+$
have the same degree on this fibre.

For every $i$ the projection formula and the tests \eqref{eq:B1} give
$HF_iv=0$: the divisor $\pi_*F_i$ is zero or a positive multiple of an
original exceptional prime, and $H$ is zero over a point of $X$.
Apply \eqref{eq:S3}. Fix one surface image $S$, multiply the vertex equation
for $i$ by $b_i$, and sum only over components whose image is that
same $S$. Any edge with two-dimensional image incident to such a
component also has image $S$ and both its ends belong to this sum.
All other incident edges already have zero $H$-difference.
The signed edge contributions pair up, giving
\begin{equation}\label{eq:horizontal-energy}
 0=\sum_{i\to S}m_i\gamma_i b_i^2
   +\sum_{\substack{e:i\to j\\ S_e\to S}}
        m_im_j[k(S_e):k(S)](b_i-b_j)^2 .
\end{equation}
Every coefficient is nonnegative, and every edge degree in the second
sum is positive. Hence $HBd_i=\gamma_i b_i=0$, and all remaining
$H(\partial d)_e$ vanish. This completes \eqref{eq:B4}. It does not force the
common value of $b_i$ to be zero on a cluster all of whose $\gamma_i$
are zero, and no such conclusion is used.

The equations \eqref{eq:B4} persist under addition or reallocation of surfaces
mapping to points, and under addition of any divisor on a point
component. These are exactly the subsequent changes made in
Section~\ref{sec:point}.

\section{Point corrections and the proof of birational invariance}\label{sec:point}

Retain the morphisms \(\pi:W\to Y\) and \(g=f\pi:W\to X\), the weighted divisors \(F_i=m_iY_i\), and the classes \(H,P,A,B,B^+\) of Section~\ref{sec:presentation}. In particular
\begin{equation}
\label{eq:point-correction-display-01}
 B=-\sum_iF_i,\qquad B^+=B+tH=\pi^*(-E+tH_Y)
\end{equation}
for a fixed positive rational \(t\), with \(-E+tH_Y\) ample on \(Y\). Each image \(g(Y_i)\) has dimension at most two. We start with the rational divisor presentation \(v=\sum_iF_i d_i\) satisfying \eqref{eq:B4}, whose numerical class is \(\pi^*z\). Throughout this section, intersection products of total degree four on \(W\), three on \(Y_i\), or two on \(S_e\) denote rational degrees. An equivalence \(\equiv\) between divisors on a component is in its own numerical divisor space. Reassignments of double surfaces will preserve the actual pushed rational cycle, before passage to numerical equivalence.

\subsection{Point-vertex tests at vanishing cost}\label{sec:point1}

We first isolate the linear estimate needed when the leading divisor forms are degenerate.

\begin{lemma}[A correction of vanishing quadratic cost]\label{lem:small-cost}
Let \(M_0,M_1,M_2\) be symmetric rational positive semidefinite matrices on \(\mathbb Q^m\), and let \(\lambda\) be a rational linear functional vanishing on
\begin{equation}
\label{eq:point-correction-display-02}
 K_* = \ker M_0\cap\ker M_1.
\end{equation}
Identify \(\lambda\) with its coefficient column in the standard basis. For every rational \(0<\delta\le1\), put
\begin{equation}
\label{eq:point-correction-display-03}
 M_\delta^*=M_0+2\delta M_1+\delta^2M_2.
\end{equation}
The equation \(M_\delta^*x_\delta=\delta\lambda\) has a rational solution. Every such solution satisfies
\begin{equation}
\label{eq:point-correction-display-04}
 0\le e_\delta:=x_\delta^{\mathsf T}M_\delta^*x_\delta
       =\delta\lambda(x_\delta)\le C_*\delta
\end{equation}
for a constant \(C_*\) independent of \(\delta\) and of the solution. If \(K_*^\perp=0\), including \(m=0\), one may take \(x_\delta=0\).
\end{lemma}

\begin{proof}
All kernels in the estimate are considered over \(\mathbb R\); they are defined by rational matrices. Positivity gives
\begin{equation}
\label{eq:point-correction-display-05}
 \ker M_\delta^*=\ker M_0\cap\ker M_1\cap\ker M_2\subset K_*.
\end{equation}
Thus \(\delta\lambda\) annihilates \(\ker M_\delta^*\). For a symmetric matrix its image is the orthogonal complement of its kernel. The system is therefore consistent over \(\mathbb R\), and rational row reduction gives a rational solution.

Suppose \(K_*^\perp\ne0\). For the standard Euclidean norm write \(x_\perp\) for the orthogonal projection of \(x\) to \(K_*^\perp\). The smallest positive eigenvalue \(c>0\) of \(M_0+M_1\) and the assumption on \(\lambda\) give, for a fixed \(C\ge0\),
\begin{equation}
\label{eq:point-correction-display-06}
 \begin{split}
 x^{\mathsf T}M_\delta^*x
 &\ge\delta x^{\mathsf T}(M_0+M_1)x
 \ge c\delta\|x_\perp\|^2,\\
 |\lambda(x)|&\le C\|x_\perp\|.
 \end{split}
\end{equation}
For a solution, the first displayed equality for \(e_\delta\) follows by pairing its equation with \(x_\delta\). If \((x_\delta)_\perp=0\), its energy is zero. Otherwise the two bounds imply \(\|(x_\delta)_\perp\|\le C/c\) and hence \(e_\delta\le(C^2/c)\delta\). If \(K_*^\perp=0\), then \(\lambda=0\) and the zero solution works. This proves the assertion without bounding the component of a solution in \(K_*\).
\end{proof}

Call \(Y_i\) a \emph{point vertex} if \(g(Y_i)\) is a point, and let \(I\) be the set of these indices. Similarly an edge is a \emph{point edge} if its double surface maps to a point. For \(x\in\mathbb Q^I\), set
\begin{equation}
\label{eq:point-correction-display-07}
 D(x)=\sum_{i\in I}x_iF_i,
 \qquad
 \begin{array}{l}
 x^{\mathsf T}M_0x=-P^2D(x)^2,\\
 x^{\mathsf T}M_1x=-PAD(x)^2,\\
 x^{\mathsf T}M_2x=-A^2D(x)^2,
 \end{array}
 \qquad \lambda(x)=vAD(x).
\end{equation}
These define rational matrices and a rational functional; no independence of the displayed divisors is needed.

\begin{proposition}[Geometric verification of the point correction]\label{prop:point-correction}
The matrices and functional just defined satisfy the hypotheses of Lemma~\ref{lem:small-cost}. For every positive rational \(\delta\le1\), let \(J=P+\delta A\), which is ample. There is a rational solution \(x_\delta\) for which the class
\begin{equation}
\label{eq:point-correction-display-08}
 v_\delta=v+JD(x_\delta)
\end{equation}
has a presentation by rational divisors on the same \(Y_i\), still satisfying every identity in \eqref{eq:B4}, and
\begin{equation}
 \begin{gathered}
 v_\delta JF_i=0\quad(i\in I),\qquad
 v_\delta^2=d z^2+e_\delta,\\
 0\le e_\delta=O(\delta),\qquad d=[k(W):k(Y)]>0.
 \end{gathered}                                                     \label{eq:B7}
\end{equation}
\end{proposition}

\begin{proof}
Consider on \(N^1(W)_{\mathbb R}\) the three divisor forms with weights \(P^2,PA,A^2\). Each has at most one positive direction, by the ordinary mixed divisor index and nef approximation. For all three, \(H\) is a positive vector. Indeed
\begin{equation}
\label{eq:point-correction-display-10}
 P^2H^2=d\,a^2H_Y^2>0.
\end{equation}
Here \(H_Y^4=h^4>0\), and \(a-\epsilon H_Y\) is ample for sufficiently small positive rational \(\epsilon\); hence \(a^2H_Y^2\ge\epsilon^2H_Y^4>0\). Likewise \(A-\eta P\) is ample for small positive \(\eta\), so \(PAH^2\ge\eta P^2H^2>0\) and \(A^2H^2\ge\eta^2P^2H^2>0\). Every \(D(x)\) is perpendicular to \(H\) for these forms, since \(H|_{Y_i}\equiv0\) for \(i\in I\). Their restrictions to the coefficient space are therefore nonpositive, which proves that \(M_0,M_1,M_2\) are positive semidefinite.

We next verify the common-kernel condition, rather than assuming it from the sign of a middle intersection. Let \(x\) be rational and in \(\ker M_0\cap\ker M_1\), and write \(D=D(x)\). For the form with weight \(P^2\), the vector \(D\) is a null vector perpendicular to its positive vector \(H\). It is consequently in the radical of the form on the entire divisor space: on \(H^\perp\) this follows from semidefinite Cauchy--Schwarz, and pairing with \(H\) is already zero. In particular
\begin{equation}
\label{eq:point-correction-display-11}
 P^2AD=0,\qquad PAD^2=0.
\end{equation}
The second equality also follows directly from \(x\in\ker M_1\). Moreover \(AP^3>0\), since \(A-\eta P\) is ample and \(P^4=d a^4>0\). Lemma~\ref{lem:pushforward}, applied to the present \(\pi:W\to Y\) with base polarization \(a\), its pullback \(P\), and ample weight \(A\), now gives
\begin{equation}
\label{eq:point-correction-display-12}
 \pi_*(AD)=0\quad\hbox{in }N^2(Y).
\end{equation}
Since \(v\equiv\pi^*z\), projection yields \(\lambda(x)=z\cdot\pi_*(AD)=0\). The common kernel has a rational basis, so this proves its required vanishing over \(\mathbb R\) as well. This is precisely where the numerical pushforward lemma, including its tests against arbitrary middle classes, is used.

For any \(x\), projection also gives \(vPD(x)=z\,a\,\pi_*D(x)=0\). To check the last zero, each \(\pi_*F_i\), for \(i\in I\), is either zero as a divisor, or a positive rational multiple of an exceptional prime of \(f\) with point image. In the latter case the point-image test in \eqref{eq:B1} is exactly \(zaE_j=0\). Thus
\begin{equation}
\label{eq:point-correction-display-13}
 vJD(x)=\delta\lambda(x),\qquad
 J^2D(x)D(y)=-x^{\mathsf T}M_\delta^*y.
\end{equation}
Choose the rational solution from Lemma~\ref{lem:small-cost}. Pairing \(v+JD(x_\delta)\) with \(JD(y)\) shows that it is zero for every \(y\), giving all point-vertex tests in \eqref{eq:B7}. Keeping both cross terms gives the sign of the correction explicitly:
\begin{equation}
\label{eq:point-correction-display-14}
 \begin{split}
 v_\delta^2
 &=v^2+2vJD(x_\delta)+J^2D(x_\delta)^2\\
 &=d z^2+2\delta\lambda(x_\delta)-e_\delta
  =d z^2+e_\delta.
 \end{split}
\end{equation}
The identity \(v^2=d z^2\) uses numerical equivalence and push-pull, including the full inseparable degree if present.

In the divisor presentation, the correction replaces \(d_i\) by \(d_i+x_{\delta,i}J|_{Y_i}\) for \(i\in I\), leaving the other divisors unchanged. Choose rational Cartier representatives for these products. On a changed vertex \(H\) is numerically zero; every incident double surface is also a point edge and has numerically zero \(H\). This proves that all the vertex and edge identities of \eqref{eq:B4} persist, including its quadratic identities. If there are no point vertices, or the complement in Lemma~\ref{lem:small-cost} is empty, take the zero correction. We require the energy estimate, not convergence of the correction cycles.
\end{proof}

For the rest of the section fix one such \(\delta\), and write \(d_i\) for the updated presentation of \(v_\delta\).

\subsection{The restricted edge system}\label{sec:point2}

Let \(\mathcal E_0\) be the set of \emph{all} point edges. In particular it includes a point edge whose two endpoints are both nonpoint vertices. Every edge vector on \(\mathcal E_0\) is extended by zero on the omitted edges of the full SNC graph. Retain all triple curves and their full triangle sums with this convention. Use the orientations of Section~\ref{sec:snc}, and put
\begin{equation}
\label{eq:point-correction-display-15}
 \begin{split}
 u_i(s)&=\sum_{e\ni i}m_{j(e,i)}\epsilon_{ie}s_e[S_e]_i,\\
 r_e(d)&=m_i m_j\deg_{S_e}\bigl(J(\partial d)_e\bigr),\qquad
 Ls=\bigl(r_e(u(s))\bigr)_{e\in\mathcal E_0}.
 \end{split}
\end{equation}
Here the terms for omitted edges in \(u_i\) are zero. The following assertion is in this fixed geometric setup; it is not an assertion about an arbitrary edge matrix with unspecified boundary conditions.

\begin{lemma}[Point-edge correction with a prescribed vertex boundary]\label{lem:point-edge-correction}
Suppose the rational presentation \(v_\delta=\sum_iF_i d_i\) satisfies \eqref{eq:B4} and the point-vertex tests \(v_\delta JF_i=0\) for \(i\in I\). Then
\begin{equation}
\label{eq:point-correction-display-16}
 Lt=-r(d)
\end{equation}
has a rational solution on \(\mathcal E_0\). Replacing \(d\) by \(d+u(t)\) preserves the actual pushed rational cycle and \eqref{eq:B4}. It gives the point-edge and point-vertex equations \eqref{eq:B13} below.
\end{lemma}

We prove the lemma by describing the full kernel of the restricted system and then checking its compatibility with the given boundary tests. Formulae \eqref{eq:S4}--\eqref{eq:S5}, first used with the true divisor \(B=-\sum_iF_i\) and weight \(J\), give
\begin{equation}
 \begin{split}
 s^{\mathsf T}r(d)&=\sum_i m_i\deg_{Y_i}\bigl(Ju_i(s)d_i\bigr),\\
 s^{\mathsf T}Ls
 &=-\sum_{e\in\mathcal E_0}m_im_j\deg_{S_e}(JB^+)s_e^2\\
 &\phantom{={}}-\sum_{C'}m_im_jm_k\deg_{C'}(J)\,\tau_{C'}(s)^2.
 \end{split}                                                       \label{eq:B8}
\end{equation}
The last sum is over every connected triple curve of the SNC divisor. Replacement of \(B\) by \(B^+\) in the first sum is legitimate because \(H|_{S_e}\equiv0\) on selected point edges; it is made only after applying the identity for \(B\). Thus \(L\) is symmetric and nonpositive. Call a selected edge \emph{positive} when \(B^+|_{S_e}\not\equiv0\). Since \(B^+\) is nef and \(J\) ample, this is equivalent to \(\deg_{S_e}(JB^+)>0\). All triple-curve coefficients in \eqref{eq:B8} are positive. Therefore
\begin{equation}
\label{eq:point-correction-display-18}
 s\in\ker L\quad\Longleftrightarrow\quad
 s_e=0\text{ on positive selected edges, and }
 \tau_{C'}(s)=0\text{ on all triple curves}.
\end{equation}
In particular the triangle condition is not discarded when one of its edges is omitted.

Set
\begin{equation}
\label{eq:point-correction-display-19}
 \begin{gathered}
 B_i^+=B^+|_{Y_i},\quad B_i=B|_{Y_i},\quad H_i=H|_{Y_i},\\
 w_i=m_i\deg_{Y_i}(J^2B_i^+),\qquad
 b_i=m_i\deg_{Y_i}(JB_i^+d_i),\qquad
 q_e=m_im_j\deg_{S_e}(J^2)>0.
 \end{gathered}
\end{equation}
Let \(Z=\{i:B_i^+\equiv0\}\) and \(R=\{1,\ldots,n\}\setminus Z\). Then \(w_i>0\) exactly on \(R\), and \(w_i=b_i=0\) on \(Z\). For the asserted strict positivity, a nef divisor perpendicular to the ample \(J\) in the strict divisor form \(\deg_{Y_i}(JUV)\) must be numerically zero. Moreover \(Z\subset I\): the pullback of an ample divisor by \(\pi|_{Y_i}\) is numerically trivial only if \(\pi(Y_i)\) is a point, in which case so is \(g(Y_i)\).

A vertex vector \(a'\) supported on \(I\) has a \emph{full} gradient \((\nabla a')_{ij}=a'_i-a'_j\) supported on \(\mathcal E_0\), because every edge incident to a point vertex is a point edge. Apply \eqref{eq:S3} with \(J\) and multiply the point-vertex equations by \(a'_i\). Since \(B_i=B_i^+\) numerically for \(i\in I\), the result is
\begin{equation}
 r(d)^{\mathsf T}\nabla a'=-\sum_{i\in I}a'_i b_i.
                                                                    \label{eq:B9}
\end{equation}
We will use \eqref{eq:B9} only for such full gradients. No \(J\)-vertex test has been assumed at a general vertex outside \(I\).

Define the divergence of a selected edge vector and the weighted graph Laplacian by
\begin{equation}
\label{eq:point-correction-display-21}
 (\operatorname{div}_q s)_i=\sum_{e\in\mathcal E_0}\epsilon_{ie}q_e s_e,
 \qquad \Delta a' =\operatorname{div}_q(\nabla a').
\end{equation}
For arbitrary vertex values the latter gradient here means the restriction of their full gradient to the selected graph. Its energy is
\begin{equation}
\label{eq:point-correction-display-22}
 (a')^{\mathsf T}\Delta a'
       =\sum_{e\in\mathcal E_0}q_e(a'_i-a'_j)^2.
\end{equation}
The zero extension of such a restricted gradient need not satisfy the triangle conditions. When we assert below that a gradient lies in \(\ker L\), its support in \(I\) and its values on positive edges will be checked separately.

\begin{lemma}[Normalization of the kernel and the nonpoint boundary]\label{lem:point-kernel}
For every \(s\in\ker L\), one can add the full gradient of a vertex vector supported on \(Z\), preserving membership in \(\ker L\) and the pairing with \(r(d)\), so that
\begin{equation}
 m_i\deg_{Y_i}(J^2u_i(s))
       =(\operatorname{div}_q s)_i=0\quad(i\in Z).                 \label{eq:B10}
\end{equation}
For a kernel vector normalized in this way there are uniquely determined scalars \(c_i(s)\), \(i\in R\), such that
\begin{equation}
 \begin{gathered}
 u_i(s)\equiv c_i(s)B_i^+\quad(i\in R),\qquad
 u_i(s)\equiv0\quad(i\in Z),\\
 c_i(s)w_i=(\operatorname{div}_q s)_i\quad(i\in R).
 \end{gathered}                                                     \label{eq:B11}
\end{equation}
These scalars are constant across each positive selected edge and satisfy
\begin{equation}
 \begin{gathered}
 c_i(s)b_i=0\quad(i\notin I),\\
 c_i(s)=0\quad(i\notin I\text{ incident to a positive selected edge}).
 \end{gathered}                                                     \label{eq:B12}
\end{equation}
All choices can be made rational when \(s\) is rational.
\end{lemma}

\begin{proof}
The Dirichlet Laplacian \(\Delta_{ZZ}\), the principal \(Z\)-block of \(\Delta\), is positive semidefinite. Its kernel consists of the vectors constant on each connected component of the selected graph entirely contained in \(Z\), and zero on every component that meets \(R\). Indeed extend a vector on \(Z\) by zero on \(R\) and use the displayed graph energy. The divergence of an edge vector has sum zero on each component entirely in \(Z\), because its internal edge contributions cancel. Hence the system
\begin{equation}
\label{eq:point-correction-display-26}
 \Delta_{ZZ}a'_Z=-(\operatorname{div}_q s)_Z,\qquad a'_R=0
\end{equation}
is consistent. Choose a solution; rational row reduction is sufficient over \(\mathbb Q\). An isolated vertex in \(Z\) has zero right-hand side and its value may be taken to be zero.

Every positive selected edge has both endpoints in \(R\), so \(\nabla a'\) is zero on such edges. Since \(a'\) is supported in \(Z\subset I\), it is a full gradient supported on the selected edges, and all its full triangle sums vanish. By the kernel characterization after \eqref{eq:B8}, adding it preserves the kernel. Formula \eqref{eq:B9} and \(b_i=0\) on \(Z\) show that the pairing with \(r(d)\) is unchanged. Its divergence is precisely \eqref{eq:B10}.

This argument also gives the harmonic extension used below. For prescribed values \(a'_R\), solve
\begin{equation}
\label{eq:point-correction-display-27}
 \Delta_{ZZ}a'_Z=-\Delta_{ZR}a'_R.
\end{equation}
The right-hand side is zero on any component entirely in \(Z\), so the same kernel test proves solvability. Set the constant to zero on each such component, including isolated vertices. Thus any rational boundary values on \(R\) admit a rational extension satisfying \((\Delta a')_i=0\) on \(Z\).

Now take a normalized \(s\in\ker L\). A nonzero coefficient \(s_e\) can occur only where \(B^+|_{S_e}\equiv0\), so \(\deg_{Y_i}(JB_i^+u_i(s))=0\) for every \(i\). On the smooth threefold \(Y_i\), the form
\begin{equation}
\label{eq:point-correction-display-28}
 (U,V)\longmapsto\deg_{Y_i}(JUV)
\end{equation}
has signature \((1,\rho(Y_i)-1)\). For \(i\in R\), the nonzero nef vector \(B_i^+\) has nonnegative square for this form. Its perpendicular is nonpositive, and any null vector in that perpendicular is a multiple of \(B_i^+\). When the square of \(B_i^+\) is positive, that multiple must be zero. For \(i\in Z\), equation \eqref{eq:B10} places \(u_i(s)\) in the strictly negative definite perpendicular to \(J\). Thus all numbers \(\deg_{Y_i}(Ju_i(s)^2)\) are nonpositive. Their positive weighted sum equals \(s^{\mathsf T}Ls=0\), by \eqref{eq:B8}. Each square therefore vanishes, giving the numerical equivalences in \eqref{eq:B11}. Intersect them with \(m_iJ^2\) to obtain its divergence formula. As \(w_i>0\), this also proves uniqueness and rationality of \(c_i(s)\) for rational \(s\).

Let \(e:i\to j\) be a positive selected edge. We check the restrictions of \(u_i(s)\) and \(u_j(s)\) to \(S_e\) before using numerical equivalence. The terms involving this edge vanish because \(s_e=0\). Other double components for the same pair \(i,j\) are disjoint from \(S_e\). On a triple curve through a third vertex \(k\), the remaining difference has coefficient
\begin{equation}
\label{eq:point-correction-display-29}
 m_k\bigl(s_{ik}(C')-s_{jk}(C')\bigr)
          =m_k s_{ij}(C')=0
\end{equation}
by its full triangle relation. This includes the case of an omitted edge, whose scalar was extended by zero. Hence \(u_i(s)|_{S_e}=u_j(s)|_{S_e}\) as divisor classes. Restricting \eqref{eq:B11} is valid for numerical divisor equivalence by the curve projection formula. Since \(B^+|_{S_e}\not\equiv0\), it follows that \(c_i(s)=c_j(s)\).

Finally take \(i\notin I\) and suppose \(c_i(s)\ne0\). The divisor \(u_i(s)\) is supported on point-image surfaces, so \(\deg_{Y_i}(JH_i u_i(s))=0\). Equation \eqref{eq:B11} implies \(\deg_{Y_i}(JH_iB_i^+)=0\). Both \(H_i\) and \(B_i^+\) are nonzero nef vectors in the strict divisor form with weight \(J\). Two such orthogonal vectors are proportional and isotropic: this follows by decomposing each along the positive vector \(J\) and applying Cauchy--Schwarz in its negative definite perpendicular. Thus
\begin{equation}
\label{eq:point-correction-display-30}
 B_i^+\equiv\alpha_i H_i\quad(\alpha_i>0),\qquad
 \deg_{Y_i}(JH_i^2)=0.
\end{equation}
The image of \(Y_i\) in \(X\) cannot have dimension two. In that case projection to this surface would express \(\deg_{Y_i}(JH_i^2)\) as a positive generic fibre degree times the positive degree of \(h^2\) on the image. Its image therefore has dimension one. The two curve-component equations in \eqref{eq:B4} now give
\begin{equation}
\label{eq:point-correction-display-31}
 \deg_{Y_i}(JH_i d_i)
       =\deg_{Y_i}(PH_i d_i)+\delta\deg_{Y_i}(AH_i d_i)=0,
\end{equation}
so \(b_i=0\). Also this vertex cannot meet a positive selected edge: on any selected edge \(H\) restricts to zero, and the displayed proportionality would make \(B^+|_{S_e}\equiv0\). These observations prove both assertions in \eqref{eq:B12}. If \(c_i(s)=0\), the first is already automatic.
\end{proof}

\subsection{Eliminating the remaining gradient obstruction}\label{sec:point3}

\begin{proof}[Proof of Lemma~\ref{lem:point-edge-correction}]
Partition \(R\) into connected clusters for the positive selected edges, including singleton vertices. Let \(\mathcal D_I\) consist of the clusters entirely contained in \(I\). On each such cluster \(D\), put
\begin{equation}
\label{eq:point-correction-display-32}
 W_D=\sum_{i\in D}w_i>0,\qquad \beta_D=\sum_{i\in D}b_i.
\end{equation}
For an arbitrary normalized kernel vector \(s\), the scalars \(c_i(s)\) in \eqref{eq:B11} are constant on each positive cluster. On a cluster meeting both \(I\) and its complement, a crossing positive edge has a nonpoint endpoint. Equation \eqref{eq:B12} makes the common scalar zero on that entire cluster. On a cluster disjoint from \(I\), its contribution \(\sum_i c_i(s)b_i\) is zero by the first part of \eqref{eq:B12}. Consequently \eqref{eq:B8} and \eqref{eq:B11} give
\begin{equation}
\label{eq:point-correction-display-33}
 s^{\mathsf T}r(d)=\sum_{D\in\mathcal D_I}c_D(s)\beta_D.
\end{equation}
It remains to prove \(\beta_D=0\) for all \(D\in\mathcal D_I\).

Prescribe the following values on \(R\):
\begin{equation}
\label{eq:point-correction-display-34}
 a'_i=\begin{cases}
       \beta_D/W_D,&i\in D\in\mathcal D_I,\\
       0,&i\in R\text{ in any other cluster}.
      \end{cases}
\end{equation}
Extend them harmonically to \(Z\), as in Lemma~\ref{lem:point-kernel}. This vector is supported on \(I\), because \(Z\subset I\), and is constant on every positive selected cluster. Its full gradient \(s^*=\nabla a'\) is therefore supported on \(\mathcal E_0\), vanishes on positive selected edges, and has zero full triangle sums. Thus \(s^*\in\ker L\); harmonicity on \(Z\) is exactly its normalization \eqref{eq:B10}.

To distinguish this special vector from the arbitrary \(s\), write
\begin{equation}
\label{eq:point-correction-display-35}
 c_i^*:=c_i(s^*)=c_i(\nabla a'),\qquad
 c_i^*w_i=(\Delta a')_i\quad(i\in R).
\end{equation}
Its constants on positive clusters are denoted by \(c_D^*\). Equations \eqref{eq:B9}, \eqref{eq:B8}, and \eqref{eq:B11}--\eqref{eq:B12} give the first four equalities in
\begin{equation}
\label{eq:point-correction-display-36}
 \begin{aligned}
 -\sum_{D\in\mathcal D_I}\frac{\beta_D^2}{W_D}
 &= r(d)^{\mathsf T}\nabla a'\\
 &=\sum_{i\in R}c_i^*b_i
  =\sum_{D\in\mathcal D_I}c_D^*\beta_D\\
 &=\sum_{i\in R}a'_i(\Delta a')_i
  =\sum_i a'_i(\Delta a')_i\\
 &=\sum_{e\in\mathcal E_0}q_e(a'_i-a'_j)^2.
 \end{aligned}
\end{equation}
Here the equality with the sum over \(R\) uses \(a'_i=\beta_D/W_D\) and \(c_i^*w_i=(\Delta a')_i\) on each \(D\in\mathcal D_I\); on the other clusters \(a'_i=0\). The extension to all vertices uses \((\Delta a')_i=0\) on \(Z\). The leftmost expression is nonpositive and the rightmost expression nonnegative. Hence both vanish and every \(\beta_D=0\).

Returning now to the arbitrary normalized \(s\), its earlier pairing formula gives \(s^{\mathsf T}r(d)=0\). The normalization preserved that pairing, so this holds for every \(s\in\ker L\). Symmetry of \(L\) proves \(r(d)\in\operatorname{im}L\). Both matrix and right-hand side are rational; row reduction therefore gives an actual rational solution of \(Lt=-r(d)\). If \(R\) is empty, \eqref{eq:B11} already makes every normalized \(u_i(s)\) numerically zero, and the same conclusion follows without a cluster sum. If \(\mathcal E_0\) is empty, take its unique empty solution. The Dirichlet argument already covers isolated vertices and components contained entirely in \(Z\).

For this solution replace \(d_i\) by \(d_i+u_i(t)\). The copies of each actual \(S_e\) on its two endpoints cancel with coefficients \(m_im_j(t_e-t_e)=0\), so the pushed rational cycle remains \(v_\delta\). Every added divisor is supported on a point-image surface; all its intersections involving \(H\) vanish, by restriction to that surface. In particular the cross terms and the squares in \(H(d_i+u_i(t))^2\) preserve \eqref{eq:B4}, as do its linear equations and the double-surface equations. By construction the new \(r_e(d)\) is zero on \(\mathcal E_0\). At a point vertex every incident edge belongs to this set; applying \eqref{eq:S3} and the unchanged test \(v_\delta JF_i=0\) yields
\begin{equation}
 J(\partial d)_e=0\quad(e\in\mathcal E_0),\qquad
 JB_i d_i=0\quad(i\in I).                                         \label{eq:B13}
\end{equation}
The letter \(t\) for this edge solution is independent of the earlier fixed scalar used in \(B^+=B+tH\). This completes the proof of the correction lemma.
\end{proof}

\subsection{The signs and the relative inequality}\label{sec:point4}

\begin{proposition}[The relative nonnegative space]\label{prop:relative-nonnegative}
The implication \eqref{eq:B1} holds. Consequently, for the original projective birational morphism \(f:Y\to X\),
\begin{equation}
\label{eq:point-correction-display-38}
 n_-\bigl(Q_Y|_{\ker f_*}\bigr)=\rho(Y)-\rho(X),
 \qquad \nu(Y)=\nu(X).
\end{equation}
\end{proposition}

\begin{proof}
For each positive rational \(\delta\le1\), use Proposition~\ref{prop:point-correction} and Lemma~\ref{lem:point-edge-correction}. The corrected presentation satisfies both \eqref{eq:B4} and \eqref{eq:B13}. The true weighted SNC identity \eqref{eq:S2} remains
\begin{equation}
\label{eq:point-correction-display-39}
 v_\delta^2
   =-\sum_i m_i\deg_{Y_i}(B_i d_i^2)
    -\sum_e m_i m_j\deg_{S_e}\bigl((\partial d)_e^2\bigr).
\end{equation}
We check the sign of every summand, including the degenerate cases.

On a nonpoint edge, \(H|_{S_e}\) is nonzero nef and \eqref{eq:B4} says that \((\partial d)_e\) is perpendicular to it. The ordinary surface index theorem makes this perpendicular nonpositive, also when the nef vector is isotropic. Thus \(\deg_{S_e}((\partial d)_e^2)\le0\). On a point edge use instead the ample restriction of \(J\) and its perpendicularity from \eqref{eq:B13}. This gives the same inequality.

At every vertex, \(H_i d_i^2=0\) in \eqref{eq:B4} gives
\begin{equation}
\label{eq:point-correction-display-40}
 \deg_{Y_i}(B_i d_i^2)=\deg_{Y_i}(B_i^+d_i^2).
\end{equation}
If \(B_i^+\equiv0\), this term is zero. Otherwise the form
\begin{equation}
\label{eq:point-correction-display-41}
 Q_i(U,V)=\deg_{Y_i}(B_i^+UV)
\end{equation}
has at most one positive direction by ample approximation and has positive vector \(J|_{Y_i}\), since \(Q_i(J,J)=w_i/m_i>0\). At a point vertex, \eqref{eq:B13} and \(B_i=B_i^+\) numerically give \(Q_i(J,d_i)=0\), so \(Q_i(d_i,d_i)\le0\).

At a nonpoint vertex, \(H_i\) is a nonzero nef divisor and the two equations \(HBd_i=H^2d_i=0\) of \eqref{eq:B4} give \(Q_i(H_i,d_i)=0\). If \(Q_i(H_i,J)>0\), the image of \(H_i\) in the nondegenerate quotient of \(Q_i\) is nonzero, has nonnegative square, and pairs positively with the positive vector \(J\). Its perpendicular in that quotient is nonpositive. Therefore again \(Q_i(d_i,d_i)\le0\), including the possibility that \(H_i\) is isotropic modulo the radical. If \(Q_i(H_i,J)=0\), apply the strict divisor form \(\deg_{Y_i}(JUV)\) to the two nonzero nef vectors \(H_i,B_i^+\). As in Lemma~\ref{lem:point-kernel}, they are proportional: \(B_i^+\equiv\alpha_iH_i\). In this case \(Q_i(d_i,d_i)=\alpha_i\deg_{Y_i}(H_i d_i^2)=0\) by \eqref{eq:B4}.

Every summand in the weighted SNC identity is consequently nonnegative. By \eqref{eq:B7},
\begin{equation}
\label{eq:point-correction-display-42}
 0\le v_\delta^2=d z^2+e_\delta,
 \qquad 0\le e_\delta=O(\delta).
\end{equation}
Let \(\delta\) tend to zero through positive rationals. Only these real numbers are taken to a limit; no convergence of presentations or correction cycles is used. Since \(d>0\), we obtain \(z^2\ge0\). Together with the support reduction and the finite-marked-data spreading of Section~\ref{sec:birred}, and the supported presentations of Sections~\ref{sec:fibre}--\ref{sec:presentation}, this proves \eqref{eq:B1} over the original algebraically closed field.

There is one scalar test in \eqref{eq:B1} for each exceptional prime. The resulting nonnegative subspace has codimension at most their number \(r\), so \(n_-(Q_Y|_{\ker f_*})\le r\). Section~\ref{sec:exceptional} supplies the reverse inequality by \(r\) independent negative directions; Section~\ref{sec:birred1} identifies \(r=\rho(Y)-\rho(X)\). Finally the orthogonal decomposition \(N^2(Y)=f^*N^2(X)\perp\ker f_*\) gives the asserted equality of \(\nu\), proving the birational part of Theorem~\ref{thm:transfer}.
\end{proof}

The variation of Picard groups in surface fibres over curves has been retained in the supported-cycle construction. Its contribution to the present relative inequality is controlled by the mixed divisor form on the actual threefold component. The argument establishes no general positivity assertion on a fourfold without the stated birational-kernel and scalar-test hypotheses.

\section{The common source and applications}\label{sec:uniruled}

\subsection{The middle numerical form of a rank-two projective bundle}\label{sec:bundle}
Let $B$ be a smooth projective integral threefold and $\pi:P=\mathbf P_B(\mathcal E)\to B$ the bundle of one-dimensional quotients of a rank-two vector bundle $\mathcal E$. Put $\xi=c_1(\mathcal O_P(1))$. The projective bundle formula and $\pi_*\xi=1$, $\pi_*\xi^2=c_1(\mathcal E)$ give
\begin{equation}
\label{eq:common-source-display-01}
 \mathrm{CH}^2(P)_{\mathbf Q}=\pi^*\mathrm{CH}^2(B)_{\mathbf Q}
            \oplus\xi\pi^*\mathrm{CH}^1(B)_{\mathbf Q}.
\end{equation}
For $a,c\in\mathrm{CH}^2(B)$ and $b,d\in\mathrm{CH}^1(B)$ the product is
\begin{equation}
\label{eq:common-source-display-02}
 Q_P(\pi^*a+\xi\pi^*b,\pi^*c+\xi\pi^*d)
      =\deg_B(ad+bc+c_1(\mathcal E)bd).
\end{equation}
Pairing separately with $\pi^*c$ and $\xi\pi^*d$ shows the numerical quotient is exactly $N^2(B)\oplus N^1(B)$. The two factors are dual by numerical equivalence. The change of coordinates $(a,b)\mapsto(a+\tfrac12c_1(\mathcal E)b,b)$ identifies the middle pairing with the hyperbolic form on these dual spaces. Thus
\begin{equation}\label{eq:bundle}
 \operatorname{inertia}(Q_P)=(\rho(B),\rho(B)),\qquad
 \rho(P)=\rho(B)+1,\qquad\nu(P)=0.
\end{equation}
The formula for the Picard number follows from the fibre degree and pullback of numerical divisors. No positivity assertion on middle cycles on $B$ is used.

\subsection{Proof of the genus-zero common-source theorem}\label{sec:source}
Let $\Phi:\mathbf P^1\times T\dashrightarrow X$ be the original dominant rational ruling. Take the reduced closure $\Gamma$ of its graph in $\mathbf P^1\times T\times X$. This supplies actual projective morphisms $g:\Gamma\to T$, $e:\Gamma\to X$ and a projection $u:\Gamma\to\mathbf P^1$. Here $e$ is dominant and generically finite by dimension. The generic fibre of $g$ over $K=k(T)$ is $\mathbf P^1_K$: the rational map from the regular proper generic curve to the proper variety $X_K$ extends at every point. Its graph is closed and is the generic fibre of the graph closure. In particular $u$ induces an isomorphism on that generic fibre.

Apply de Jong's theorem on families of curves and alterations \cite[Theorem 2.4, specifically (iii) and (vii)(b)]{deJong97}, with trivial group and empty marked locus, to $g$. It gives a commutative diagram
\begin{equation}
\label{eq:common-source-display-04}
\begin{array}{ccc}
 C_1&\longrightarrow&\Gamma\\
 \downarrow&&\downarrow\\
 B_1&\longrightarrow&T
\end{array}
\end{equation}
of projective alterations, with $C_1\to B_1$ a projective semistable family and smooth irreducible generic fibre. The key requirement is property (2.2.2), imposed by Theorem 2.4(vii)(b): on the generic fibre it gives the normalization of a component of the original base-changed generic curve. Here that curve is already $\mathbf P^1$, normal and geometrically integral. Its map to the original projective line has degree one. Projectivity of both arrows follows from (iii) and property (2.2.7). We specifically do not replace (vii)(b) by a stable alteration of the generic curve of unknown degree.

Apply Lemma 5.7 of \cite{deJong97} to obtain a finite generically \'etale alteration $B_2\to B_1$ for which the pullback $C_2\to B_2$ is quasi-split semistable. The generic projective line and its coordinate map remain unchanged after this base extension. Since $T$ is projective, $B_1$ and $B_2$ are projective. Choose a proper closed locus $D_2\subset B_2$ containing the non-smooth-fibre locus. Apply de Jong \cite[Theorem 4.1]{deJong96} only to the base pair $(B_2,D_2)$. There is an alteration $B\to B_2$ with $B$ smooth projective and with the inverse image of $D_2$ contained in a strict normal-crossings divisor $D$. The alteration source is proper since its map to the projective base is proper. Its open immersion into the regular projective completion supplied by the theorem is therefore closed and equals that integral completion.

Set $C=C_2\times_{B_2}B$. Flatness over the integral base embeds its affine coordinate rings over base affines into the generic-fibre rings; the generic fibre is integral, and nonempty opens meet it by flatness and finite presentation. Consequently $C$ is integral. The quasi-split semistable family is preserved by base change and is smooth off $D$. The retained projections yield a projective morphism $c:C\to\mathbf P^1\times B$. To see projectivity, use its closed graph in the product over $B$, projective over $\mathbf P^1\times B$. Its generic-fibre map is an isomorphism by the choice of (vii)(b), hence $c$ is birational.

Finally \cite[Proposition 5.11]{deJong97} supplies a projective modification $r:W\to C$ with regular integral source, with centre in the singular locus. Its hypothesis is precisely the quasi-split semistable curve over the regular base with normal-crossings discriminant already arranged here. Only this controlled total-space modification is used. Over the perfect field $k$, $W$ is smooth; it is also projective. The composites
\begin{equation}
\label{eq:common-source-display-05}
 \mathbf P^1\times B\xleftarrow{c\circ r} W
 \longrightarrow C\longrightarrow C_1\longrightarrow\Gamma\longrightarrow X
\end{equation}
are the arrows of Theorem~\ref{thm:common-source}. The left is projective birational; the right is a composite of proper dominant maps of integral varieties of equal dimension, so is surjective generically finite. Inseparable degrees are allowed. This proves the theorem.

\subsection{The fourfold application}
For $n=4$, apply \eqref{eq:bundle} with $\mathcal E=\mathcal O_B^2$ and both parts of Theorem~\ref{thm:transfer} to the two common-source arrows. We obtain
\begin{equation}
\label{eq:common-source-display-06}
 0\le\nu(X)\le\nu(W)=\nu(\mathbf P^1\times B)=0.
\end{equation}
The nondegeneracy of the primitive numerical form established in Section~\ref{sec:introduction} now implies its positive definiteness, giving Theorem~\ref{thm:uniruled}. No restriction is imposed on the transcendence degree of the algebraically closed ground field. In particular the statement is not confined to finite-field varieties or those admitting a lift.

\begin{corollary}\label{cor:fano}
Every smooth projective integral fourfold in characteristic $p>0$ with $-K_X$ nef and not numerically trivial has positive definite numerical primitive middle form. This includes all smooth Fano fourfolds and all smooth hypersurfaces $X_d\subset\mathbf P^5$ of degree $1\le d\le5$.
\end{corollary}
\begin{proof}
The rational-curve theorem in \cite[Theorem 4.5]{Debarre}, with ordinary rather than separable uniruledness as in Definition 4.1 there, gives uniruledness under the stated anticanonical hypothesis. It is a consequence of the rational-curve theory of Koll\'ar \cite[Corollary IV.1.14]{Kollar}. Apply Theorem~\ref{thm:uniruled}. For the hypersurface class, adjunction gives $-K_{X_d}=(6-d)h$, which is ample. This uses the actual smoothness hypothesis, including in characteristics dividing $d$.
\end{proof}

\subsection{A non-Fano classical test case}
The application is not restricted to Fano varieties. For example, over an algebraically closed field of characteristic $5$ consider the smooth Fermat sextic
\begin{equation}
\label{eq:common-source-display-07}
 X=\bigl\{x_0^6+x_1^6+\cdots+x_5^6=0\bigr\}\subset\mathbf P^5 .
\end{equation}
Its canonical bundle is trivial by adjunction, and it is unirational by Shioda and Katsura \cite[Theorems II and III; Theorem 4.1]{SK}, since $5\equiv-1\pmod{6}$. This classical example in positive characteristic does not permit a uniform exclusion of all sextic hypersurfaces from uniruledness. Theorem II of the same work says that the $\ell$-adic cohomology is spanned by algebraic cycles. The middle Betti number is $2606$: indeed $c(T_X)=(1+h)^6/(1+6h)$ has degree-four coefficient $435h^4$, so the Euler characteristic is $435\cdot6=2610$; by the cohomological hyperplane theorem and duality the four non-middle even Betti numbers are one, and the odd Betti numbers vanish. Full algebraicity and cohomological Poincar\'e duality identify the dimension of the numerical middle space with $2606$ in this example (the intersection pairings of algebraic classes have full rank). Similarly $\rho(X)=1$. Hence its numerical primitive space has dimension $2605$, and its form is positive definite by Theorem~\ref{thm:uniruled}. The positivity of this Hermitian example is itself classical: Shimada \cite[Theorem 1.1 and Corollary 1.2]{Shimada} proves the corresponding numerical lattice theorem directly, and Harashita \cite[Theorems 1.1 and 1.2]{Harashita} gives a recent elementary proof and explicit Gram information. The example recovers a known special case and illustrates the geometric range of Theorem~\ref{thm:uniruled}, rather than claiming new positivity for this model or any general numerical--homological comparison.

\section{The exact five-dimensional boundary}\label{sec:five}

The elementary projective-bundle calculation in dimension four cannot simply be repeated to prove all numerical codimension-two positivity on uniruled fivefolds.

\begin{proposition}\label{prop:five}
Let $X$ be any smooth projective integral fourfold, let $h$ be ample rational, let $Y=\mathbf P^1\times X$, and let $\pi:Y\to X$ and $t$ denote the projection and the projective-line hyperplane class. Set $H=\pi^*h+t$ and
\begin{equation}
\label{eq:fivefold-boundary-display-01}
 P_H^2(Y)=\ker(H^2:N^2(Y)\to N^4(Y)),\qquad
 q_H(u,v)=\deg_Y(uvH).
\end{equation}
There is the orthogonal direct sum
\begin{equation}
\label{eq:fivefold-boundary-display-02}
 P_H^2(Y)=\pi^*P_h^2(X)\ \perp \{(\pi^*h-2t)\pi^*E:E\in N^1(X),\ \deg_X(h^3E)=0\}.
\end{equation}
The forms on the summands are respectively $Q_X$ and $-3$ times the ordinary divisor form $\deg_X(h^2EF)$. Thus the full primitive form is nondegenerate and
\begin{equation}
\label{eq:fivefold-boundary-display-03}
             n_-(q_H|_{P_H^2(Y)})=\nu(X).
\end{equation}
\end{proposition}
\begin{proof}
The numerical projective bundle formula gives $u=\pi^*\alpha+t\pi^*D$ for unique $\alpha\in N^2(X)$ and $D\in N^1(X)$. The ordinary divisor index and numerical duality give the unique decomposition $\alpha=z+hE$ with $z\in P_h^2(X)$, and show that $h^2:N^1(X)\to N^3(X)$ is an isomorphism. Suppressing $\pi^*$, since $t^2=0$,
\begin{equation}
\label{eq:fivefold-boundary-display-04}
 H^2(\alpha+tD)=h^3E+t h^2(2E+D).
\end{equation}
The two terms belong to distinct summands of $N^4(Y)$, so primitivity is equivalent to $\deg_X(h^3E)=0$ and $D=-2E$. Mixed products under $q_H$ vanish since $hz=0$ numerically. Finally $(h-2t)^2(h+t)=h^3-3h^2t$, and the $h^3EF$ term has degree exceeding the dimension of $X$. Therefore
\begin{equation}
\label{eq:fivefold-boundary-display-05}
 q_H(z+(h-2t)E,w+(h-2t)F)=Q_X(z,w)-3\deg_X(h^2EF).
\end{equation}
The divisor index makes the second form positive definite on the hyperplane $\deg_X(h^3E)=0$, and the first is nondegenerate of negative index $\nu(X)$.
\end{proof}

The proposition is an exact persistence result, not a known counterexample to the conjectural sign. Since $Y$ is uniruled for any $X$, codimension-two numerical Hodge positivity on all uniruled fivefolds would imply it on every smooth projective fourfold. The result of this paper concerns actual morphisms and the indicated dimension-four numerical form: it does not establish invariance under a birational rational map without an appropriate common smooth birational source, nor general numerical or cohomological Hodge positivity.


\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

When using a result from this paper, please cite the relevant theorem and the version of the paper used.


\end{document}